\documentclass[11pt]{article}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{pgfplots}
\pgfplotsset{compat=1.16}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\newcommand{\paperTitle}{Prophet Inequalities for Present-Biased Selection}
\newcommand{\paperAuthor}{Dimitris Moustakas}
\hypersetup{pdftitle={\paperTitle},pdfauthor={\paperAuthor}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\pos}[1]{(#1)_+}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{\paperTitle}
\author{\paperAuthor}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}
    \ifx\@author\@empty\else
      \medskip{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \fi
  \end{center}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
A seller has $r$ interchangeable units and receives $n$ i.i.d.\ offers
one at a time. He gives future payments weight
$\beta$ relative to a payment today and correctly anticipates the
choices of his future selves. He could gain by committing to an
online rule, and gain further by seeing all the offers in advance.
We prove that his worst-case share of the prophet's reward is
asymptotic to the smaller of the classical prophet ratio and
$r/[r+(n-r)(1-\beta)]$, his exact guarantee against commitment.
The approximation is uniform in $r$ and $\beta$.

On every sequence of laws approaching the worst case in relative
terms, the smaller of the two proportional losses tends to zero.
When the two guarantees coincide, either loss alone can account for
the entire shortfall in the limit. The proof compares the seller
with a committed seller who faces capped offers and reserves a few
dates for selling any remaining units. For one unit and $n\ge2$,
the relative error in the approximation is largest precisely where
the two guarantees coincide. This maximum is of order $n^{-2}$.
\end{abstract}

\section{Introduction and result}

A seller has one unit and two independent offers. The second offer
has mean one. Before seeing either offer he would like to turn down
any first offer below one. Once the first offer arrives, accepting it
means getting paid today. If he gives tomorrow's payment weight
$\beta<1$, he takes any offer of at least $\beta$. How much would
he gain by committing to a rule in advance? How much more would he
gain by seeing both offers before deciding?

Suppose there are $n$ offers for $r$ interchangeable units. Each
offer is for one unit and must be accepted or declined on arrival.
At each date the seller gives every future payment weight
$\beta\in[0,1]$ relative to a payment today. He takes a feasible
offer when indifferent. He is \emph{sophisticated} in the sense
that he correctly anticipates the decisions of his future selves
\cite{OR99,OR01}.

Following a suggestion of Cristi and Oren \cite{CO24}, we compare
his expected reward $R$ with that of a prophet who sees all the
offers and takes the best $r$. Write $P$ for the prophet's expected
reward and $O$ for the best expected reward the seller can obtain by
committing to an online rule. In each case the reward is the sum of
the payments received.

Let the offers be independent draws from a known law $F$ on
$[0,\infty)$ with finite positive mean. Taken separately, the two
comparisons give
\[
 \inf_F\frac OP=\alpha_{n,r},\qquad
 \inf_F\frac RO=u_{n,r}(\beta)
     :=\frac{r}{r+(n-r)(1-\beta)} .
\]
The first ratio is the classical i.i.d.\ prophet ratio. The second
equality holds even for dependent offers of equal mean
(Theorem~\ref{th:commit}). Multiplying gives
$R/P\ge\alpha_{n,r}u_{n,r}(\beta)$. But in taking the two infima
we were free to choose $F$ twice. Can both losses be substantial
on a law that makes $R/P$ nearly as small as possible?

\begin{theorem}\label{th:units}
As $n\to\infty$, uniformly in $1\le r\le n$ and $0\le\beta\le1$,
\begin{equation}\label{eq:multi-envelope}
 C_{n,r}(\beta):=\inf_F\frac RP
       =(1+o(1))\min\{\alpha_{n,r},u_{n,r}(\beta)\}.
\end{equation}
For any sequences $r=r_n$, $\beta=\beta_n$ and $F=F_n$,
\begin{equation}\label{eq:separation}
 \frac{R/P}{C_{n,r}(\beta)}\longrightarrow1
 \quad\Longrightarrow\quad
 \min\left\{1-\frac RO,\,1-\frac OP\right\}\longrightarrow0 .
\end{equation}
\end{theorem}

For fixed $r$, put $\alpha_{*,r}=\lim_n\alpha_{n,r}$. If
$n(1-\beta_n)\to\theta<\infty$, then
\begin{equation}\label{eq:multi-curve}
 C_{n,r}(\beta_n)\longrightarrow
 \min\left\{\alpha_{*,r},\frac r{r+\theta}\right\}.
\end{equation}
The two terms agree at $\theta_r=r(\alpha_{*,r}^{-1}-1)$.
Consider laws approaching the worst case as in \eqref{eq:separation}.
Below $\theta_r$ we must have $R/O\to1$. Indeed, if $O/P$ were
close to one, $R/O$ would have to be close to $\alpha_{*,r}$,
below its guarantee. Above $\theta_r$ the same argument gives
$O/P\to1$.

At $\theta_r$ the value of the product $R/P$ alone allows both
ratios to stay strictly below one. Yet the only possible limits of
$(R/O,O/P)$ are
\[
             (1,\alpha_{*,r})\qquad\text{and}\qquad
             (\alpha_{*,r},1).
\]
Both occur. One can even alternate between the two kinds of laws,
which is why \eqref{eq:separation} takes the smaller loss at each
horizon.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=.80\linewidth,height=4.95cm,
 xmin=0,xmax=2.5,ymin=.16,ymax=.84,
 axis lines=left,axis line style={black!65}, tick align=outside,
 xtick={0,0.5,1,1.5,2,2.5},ytick={0.2,0.4,0.6,0.8},
 ymajorgrids,grid style={black!10},clip=false,
 xlabel={Scaled bias $\theta$},ylabel={Fraction of prophet reward},
 tick label style={font=\small},label style={font=\small}]
\addplot[very thick,blue!55!black,domain=0:0.341489,samples=2]{0.74544033};
\addplot[very thick,blue!55!black,domain=0.341489:2.5,samples=100]{1/(1+x)};
\addplot[dashed,thick,black!55,domain=0:2.5,samples=100]{0.74544033/(1+x)};
\addplot[densely dotted,black!55] coordinates {(0.341489,0.16) (0.341489,0.74544033)};
\addplot[only marks,mark=*,mark size=1.65pt,blue!55!black] coordinates {(0.341489,0.74544033)};
\node[anchor=south west,font=\small] at (axis cs:.36,.74544033) {$\theta_*$};
\node[anchor=south west,font=\small,text=blue!55!black] at (axis cs:1.28,.45) {Exact limit};
\node[anchor=north east,font=\small,text=black!75] at (axis cs:1.25,.31) {Product bound};
\end{axis}
\end{tikzpicture}
\caption{One unit and $n(1-\beta_n)\to\theta$. The solid curve is
the limiting worst-case share of the prophet's reward. The dashed
curve is the product $\alpha_{*,1}/(1+\theta)$ of the two guarantees.
They differ most at $\theta_*=\theta_1$.}
\label{fig:curve}
\end{figure}

\subsection{Proof strategy}

Each term in the minimum gives an upper bound at every horizon.
Indeed, $R\le O$. For the other bound, suppose $\beta<1$ and take
a mean-one offer that usually pays just above $\beta$ and very
rarely pays much more.
The seller takes the first $r$ offers. A committed seller takes
every high offer while he has units left and turns down a low
offer whenever he can still sell all remaining units later.
He matches the prophet on every realization. These laws approach
the commitment bound as the high payment tends to infinity and the
low payment decreases to $\beta$.

For the lower bound the difficulty is that a premature sale changes
the choices left to later selves. Even an increase in what the seller
can earn after a sale may lower his reward by inducing him to sell
too soon. In Section~\ref{sec:capping} we cap the offers so that the
expected amount removed from each draw covers the loss from selling
too soon at any given continuation value. We show that the
sophisticated seller earns at least what a committed seller can earn
on the capped offers.

Suppose $r$ is fixed and $n(1-\beta)$ is bounded. By reserving a
short final sample the committed seller can secure a payment of at
least $b$ on each unit with high probability. On the earlier offers
he uses the optimal rule for the excess above $b$. With the
prophet's reward normalized to one, this gives, up to a vanishing
error, the lower bound
\[
             x+\alpha_{n,r}\bigl(1-(1+n(1-\beta)/r)x\bigr)_+,
              \qquad x=rb .
\]
The minimum is attained at $x=0$ or $x=r/(r+n(1-\beta))$. At
$\theta_r$ the limiting expression is constant between these
endpoints. Why can we exclude an interior value of $x$? Such a value
would leave a substantial part of the prophet's reward in the
excesses. Over the first half of the horizon an extra unit would
then be worth strictly more than $b$ to the committed seller. We
show that the cap would remove more than is needed to cover
premature sales.

For one unit we also find the largest relative error in
\eqref{eq:multi-envelope} at each horizon (Theorem~\ref{th:stopping}).
Section~\ref{sec:both} shows how both losses can persist if the offer
laws differ across dates or if the seller expects his future selves
to follow the optimal committed rule. With one unit this optimism
can only help him. With two units it can hurt him
(Section~\ref{sec:beliefs}).

\subsection{Related work}

O'Donoghue and Rabin \cite{OR99,OR01} show that sophistication
can aggravate the welfare loss from taking an immediate reward too
soon. They also allow for partial naivety. Heidhues and Strack
\cite{HS21} study what the timing of a single acceptance reveals
about present bias. Their cutoff recursion specializes to ours for
one sale, up to the convention at indifference. Grenadier and Wang
\cite{GW07} study investment timing. Li, Nasiry and Yu \cite{LNY21}
compare the stopping regions of naive, sophisticated and time-consistent
agents. With several sales, both accepting and declining can leave
further choices to the seller.

For one sale, independence alone gives the committed seller half the
prophet's reward \cite{KS78}, even with a single threshold \cite{SC84}.
Kleinberg and Weinberg \cite{KW12} obtain the same guarantee for
matroids. D\"utting et al.\ \cite{DFKL20} recover it through balanced
prices. For one sale the resulting threshold is $P/2$. A sophisticated
seller with $\beta=1/2$ uses half his own continuation value, which
may be much smaller. Other behavioral prophet inequalities concern
reference-dependent loss aversion \cite{KKO22,CGW23}. In Correa,
Gergatsouli and Ziliotto \cite{CGZ26}, commitment means that each
inspected offer must be accepted immediately or discarded for good.
Here commitment fixes the rule for all future decisions.

For i.i.d.\ offers and one unit, Hill and Kertz \cite{HK82} determine
the classical ratio for every horizon. Kertz \cite{Kertz86} finds its
limit and Correa et al.\ \cite{CFHOV21} construct rules attaining
the limiting share. For several units we use the ratios studied by
Jiang, Ma and Zhang \cite{JMZ26}. Brustle, Perez-Salazar and Verdugo
\cite{BPV26} give asymptotic lower bounds. A continuum-game
characterization appears in \cite{Anon26}. For two units, Fang
\cite{Fang26} proves that $\alpha_{n,2}>\alpha_{*,2}$ for every
$n\ge2$ and determines the leading term of the difference.
We give a short proof of
existence of the fixed-capacity limit in Appendix~\ref{app:rational}.
Kong and Murthy \cite{KM26} study rational selection for fixed offer
laws in extreme-value domains of attraction.

Kleinberg, Oren and Raghavan \cite{KOR16} bound the cost incurred by
a sophisticated agent on a task graph. We apply their argument by
charging the seller for the offers he passes up. The sum of what he
earns and what he is charged is the same under every rule. Fomin,
Fraigniaud and Golovach \cite{FFG22} give a present-biased agent the
weights of all elements of a matroid and a choice of which element
to add next. Such an agent can build an optimal basis. Here the
arrival order is fixed.

\section{The value of commitment}\label{sec:commit}

The guarantee against commitment depends only on how many sales the
seller can make and how many dates can be used for a sale. We prove
this for a matroid of feasible sets of sales. The offers can be
dependent and need only have the same mean.

Index the offers by their arrival dates, $E=\{1,\ldots,n\}$. The
feasible sets are the independent sets $\mathcal I$ of a matroid
$M=(E,\mathcal I)$ of rank $r$. The rank of a set of dates is the
greatest size of an independent subset. Write
$S=\{i:\{i\}\in\mathcal I\}$ for the set of nonloops and $m=|S|$.
For $r$ interchangeable units the matroid is $U_{r,n}$, in which
every set of at most $r$ dates is feasible. We assume $r\ge1$ when
taking ratios.

The offers have a known joint law and are nonnegative and integrable. At date $i$ the seller observes $X_i$ and must decide whether to accept it.
He may accept only if his previous acceptances together with $i$ form an independent set.
He then receives $X_i$ immediately.
In matroid terms, acceptance contracts $i$ and rejection deletes it.
The seller observes even infeasible offers, including those at loops, since they may convey information about later offers.
His decisions affect neither future offer values nor which offers he observes.

Write $h_i$ for the history through the observation of $X_i$ and
$A_i$ for the indicator of acceptance. The self at date $i$ chooses
$A_i$ to maximize
\begin{equation}\label{eq:utility}
 X_i A_i+\beta\,\E\!\left[\sum_{j>i}X_j A_j\,\middle|\,h_i\right].
\end{equation}
A sophisticated seller correctly anticipates the choices of his
future selves. A \emph{fully naive} seller expects them to follow
the optimal online rule for $\beta=1$. Both accept a feasible offer
when indifferent, including an offer of zero at $\beta=0$.

Before the first date all payments still lie in the future. For
$\beta>0$ the present-bias factor is common to all payments, so the
seller would commit to the online rule maximizing $\E\sum_i X_i A_i$.
We use this criterion also at $\beta=0$. As before, $O$ is the
maximum, $R$ the sophisticated seller's expected reward and
$P=\E\max_{A\in\mathcal I}\sum_{i\in A}X_i$ the prophet's. Write $N$
for the naive seller's expected reward.

\begin{theorem}[Commitment]\label{th:commit}
Let $M$ be an ordered matroid of rank $r\ge1$ with $m$ nonloops.
For every $\beta\in[0,1]$,
\begin{equation}\label{eq:commit}
 \inf_{\text{equal-mean joint laws}}\frac RO
 =\inf_{\text{i.i.d.\ laws}}\frac RO
 =u_{m,r}(\beta):=\frac{r}{r+(m-r)(1-\beta)}.
\end{equation}
Writing $\mu>0$ for the common mean, the additive bound $O-R\le(1-\beta)(m-r)\mu$ is also sharp over i.i.d.\ laws.
\end{theorem}

The \emph{eager} policy accepts every feasible offer. Its basis
$B_{\rm gr}$ depends only on the matroid and the arrival order, so
its expected reward is $g=\sum_{i\in B_{\rm gr}}\E X_i$. Write
$T=\sum_{i\in S}\E X_i$ for the expected sum of all offers at
nonloops.

\begin{lemma}\label{lem:bounds}
For any known exogenous joint law,
\begin{equation}\label{eq:bounds}
 R\ge g,\qquad O\le\beta R+(1-\beta)T,\qquad N\ge\beta O .
\end{equation}
\end{lemma}
\begin{proof}
At a feasible offer $x$, let $a$ and $d$ be the sophisticated
continuation rewards after accepting and declining, conditional on
the current observation. Acceptance gives $x+a$. Rejection requires
$x+\beta a<\beta d$, so $d\ge x+a$. In either case the seller earns
at least $x+a$. By induction $a$ is at least the eager policy's
continuation after accepting the offer, which proves $R\ge g$.
This part of the proof works for any hereditary feasibility constraint.

For the second inequality, charge $X_i$ for each unaccepted offer at
a date $i\in S$, even if earlier sales have made it infeasible. At
any history the seller's payments and these charges add up to the
same total under every rule, since his decisions do not affect the
offers. Maximizing his perceived reward therefore minimizes his
perceived cost.
The following induction is the stochastic form of \cite[Theorem~2.1]{KOR16}.
At a decision, let $c_a\ge0$ be the immediate cost of action $a$ and $J_a,I_a$ its sophisticated and optimal expected continuation costs.
If $\beta J_a\le I_a$ for every action, the sophisticated choice $s$ satisfies
\[
 \beta(c_s+J_s)\le c_s+\beta J_s=\min_a(c_a+\beta J_a)\le\min_a(c_a+I_a).
\]
Conditioning and iterating gives $\beta(T-R)\le T-O$.

For the naive bound apply the reward argument of \cite[Claim~4.2]{KOR16}.
If action $a$ pays $z_a\ge0$ and its optimal continuation is $V_a$, the naive self maximizes $z_a+\beta V_a$.
Induction bounds its actual continuation below by $\beta V_a$, so its actual return is at least $\max_a(z_a+\beta V_a)\ge\beta\max_a(z_a+V_a)$.
\end{proof}

\begin{lemma}[Two offer values]\label{lem:twoval}
If all offers take values in a common two-point set $\{a,H\}$, $0\le a\le H$, an online rule attains the prophet on every realization.

Conversely, let $\mathcal I$ be a nonempty hereditary family of feasible sets on a finite ground set. If for every arrival order an online rule attains the prophet in expectation under i.i.d.\ Bernoulli$(1/2)$ offers, then $\mathcal I$ is a matroid.
\end{lemma}
\begin{proof}
In the residual matroid accept a feasible high offer.
Accept a low offer if and only if it is a coloop, an element of every remaining basis.
A feasible high element belongs to some maximum-weight basis by exchange.
A low noncoloop can be excluded from some such basis, again by exchange.
Each decision preserves an optimal completion for every realization of the remaining offers.

For the converse, suppose augmentation fails. There are feasible sets $I,J$ with $|I|<|J|$ such that $I\cup\{e\}$ is infeasible for every $e\in J\setminus I$. Present $I$ first, then $J\setminus I$, then the remaining elements. Every binary realization has positive probability, so equality in expectation requires equality on each one. If the ones occur exactly on $I$, the rule must take all of $I$. If they occur on $I\cup J$, the rule sees the same prefix and takes all of $I$ again. It cannot take another one, whereas the prophet can take $J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:commit}]
The common mean gives $g=r\mu$ and $T=m\mu$. By \eqref{eq:bounds}, $R\ge r\mu$ and
$O-R\le(1-\beta)(m\mu-R)\le(1-\beta)(m-r)\mu$.
Dividing by $R$ gives $O/R\le 1+(1-\beta)(m-r)/r$.

For sharpness take $\beta<1$, choose $\beta<a<1<H$, and draw each offer independently with
\begin{equation}\label{eq:two}
 \Prob(X=H)=q=\frac{1-a}{H-a},\qquad \Prob(X=a)=1-q .
\end{equation}
The mean is one.
If all later selves are eager, their expected rewards equal the ranks of the respective residual matroids.
Accepting a feasible noncoloop costs one unit of expected future reward, and accepting a coloop costs zero.
Since $a>\beta$, the current self strictly accepts every feasible offer.
Induction gives $R=r$.

Let $B_q$ be the set of high offers.
A largest independent subset of $B_q$ extends to a basis, so the maximum number of high elements in a basis is $\rk_M(B_q)$.
Lemma~\ref{lem:twoval} gives
\begin{equation}\label{eq:two-prophet}
 O=P=ra+(H-a)\E\rk_M(B_q).
\end{equation}
The rank is at most $|B_q\cap S|$, with equality when this count is one. Hence $mq(1-q)^{m-1}\le\E\rk_M(B_q)\le mq$.
Since $(H-a)q=1-a$, we have $O\to ra+m(1-a)$ as $H\to\infty$.
Let $a\downarrow\beta$ and scale the offers by $\mu$ to obtain sharpness in both bounds.
At $\beta=1$ online optimality gives both conclusions.
\end{proof}

Thus the sharp prophet ratio on common two-point laws with equal
marginal means is $u_{m,r}(\beta)$. A smaller ratio requires at least
three offer values. Dividing the offers in \eqref{eq:two} by $H$
puts them in $[0,1]$ but sends their mean to zero.
Appendix~\ref{app:bounded} considers a prescribed mean on $[0,1]$.

\paragraph{Unequal means.}
Even for one unit, $R/O$ can be exponentially small. For $0<\beta<1$, consider the deterministic sequence
\[
 \beta^{n-1},\ \beta^{n-2},\ \ldots,\ \beta,\ 1 .
\]
Each self takes the current offer, anticipating that the next self would do the same. Thus $R/O=\beta^{n-1}$. This is the reward example of Kleinberg, Oren, and Raghavan \cite[Example~4.1]{KOR16} at indifference. Replacing $\beta$ in the sequence by any $\gamma\in(\beta,1)$ makes every choice strict and gives $R/O=\gamma^{n-1}$.

\paragraph{Geometric discounting.}
Even offers with a common mean can have different values at date one.
Suppose the seller also discounts future payments by a factor
$0<\delta\le1$ per period. In \eqref{eq:utility} the weight on
$X_j A_j$ for $j>i$ becomes $\beta\delta^{j-i}$. Multiplying the
objective by $w_i=\delta^{i-1}$ gives \eqref{eq:utility} for the
offers $Y_i=w_iX_i$. Write $R_M^{\beta,\delta},N_M^{\beta,\delta},
O_M^\delta,P_M^\delta$ for rewards measured in these date-one units.
Lemma~\ref{lem:bounds} applies with $g$ and $T$ computed on $Y$.
Equal means and identical distributions refer to the original offers
$X_i$. Appendix~\ref{app:discount} gives the sharp guarantee against
commitment for equal-mean joint laws.

For i.i.d.\ offers of finite positive mean write
\[
 A_M(\beta,\delta)=\inf_F R_M^{\beta,\delta}/O_M^\delta,\qquad
 C_M(\beta,\delta)=\inf_F R_M^{\beta,\delta}/P_M^\delta .
\]
Replacing $R$ by $N$ gives $A_M^N$ and $C_M^N$. We omit $M$ and
$\beta$ when understood, and $\delta$ when it equals one.

\section{The prophet comparison}\label{sec:rank}

Throughout this section the offers are i.i.d.\ with finite positive
mean and $\delta=1$. For $U_{r,n}$ we use subscripts $n,r$ in place
of $M$. The examples in Section~\ref{sec:commit} give
$C_{n,r}(\beta)\le u_{n,r}(\beta)$, and $R\le O$ gives
$C_{n,r}(\beta)\le\alpha_{n,r}$.

We first prove the matching lower bound when $r$ grows or when
$r$ is fixed and $n(1-\beta)$ tends to infinity. In both cases an
independently marked set of dates will contain enough offers to sell
almost all the units in expectation. For fixed $r$ and bounded
$n(1-\beta)$ the probability of too few marks can stay bounded away
from zero. We treat that case in Section~\ref{sec:capping}.

\subsection{A bound for ordered matroids}

For a single offer $X$ with mean $\mu$, write $L_X(t)=\E(X-t)_+$ for the unconditional expected excess above $t$.

Let $B_p$ contain each element independently with probability $p\in[0,1]$.
Its expected rank as a fraction of capacity is $\rho_M(p)=\E\rk_M(B_p)/r$.
Expected rank under independent sampling also appears in work on the correlation gap of matroids \cite{Yan11,HKLV25}.

\begin{theorem}[Sampled rank]\label{th:rank}
Let $M$ be an ordered matroid of rank $r\ge1$ with $m$ nonloops. Put $D=\beta r+(1-\beta)m$ and $p=D/m$. Then
\begin{equation}\label{eq:rank}
 \frac{\E\rk_M(B_p)}{D}\le C_M(\beta)\le \frac rD .
\end{equation}
More generally, if $\alpha_M=\inf_F O_M/P_M$ over i.i.d.\ offers, then
\[
 u_{m,r}(\beta)\max\{\rho_M(p),\alpha_M\}
 \ \le\ C_M(\beta)\ \le\ \min\{u_{m,r}(\beta),\alpha_M\}.
\]
\end{theorem}
\begin{proof}
Fix the offer law and write $P=P_M$.
At a feasible offer let $A$ be the expected future reward from deleting the current element (declining) and $B$ that from contracting it (accepting).
Independence makes both values known before the offer is observed.
Define
\[
 Q(A,B)=\E\max\{X+B,\,\beta A+(1-\beta)B\}.
\]
At the sophisticated continuation values the agent takes the offer when the first term is at least the second.
If he declines, $X<\beta(A-B)$, so $A>B$ and his actual continuation $A$ is at least the second term.
Thus $Q$ bounds his value below.
Both arguments enter $Q$ monotonically.
We can therefore iterate this lower bound backwards, starting at zero and skipping loops.

Every feasible set is contained in $S$, so for $t\ge0$ the prophet earns at most $rt+\sum_{i\in S}(X_i-t)_+$. Thus $P\le rt+mL_X(t)$ and, at $t=0$, $P\le m\mu$.
Put $d=A-B$.
When $d\ge0$, use the former bound at $t=\beta d$ to obtain
\[
 Q(A,B)=B+\beta d+L_X(\beta d)\ \ge\ P/m+(1-p)A+pB .
\]
When $d<0$, $Q(A,B)=B+\mu$ and the same inequality follows from $P\le m\mu$.
Throughout the recursion, $P$, $m$ and $p$ refer to the original matroid and offer distribution.

The resulting linear recursion pays $P/m$ at each feasible element, contracts it with probability $p$, and otherwise deletes it.
Mark each element independently with probability $p$.
Contracting a feasible marked element is greedy selection on $B_p$.
Feasibility is determined before its mark is seen, so $\E\rk_M(B_p)$ is $p$ times the expected number of feasible elements encountered.
This gives the lower bound in \eqref{eq:rank}.
The two-point distributions in the proof of Theorem~\ref{th:commit} give $C_M(\beta)\le u_{m,r}(\beta)=r/D$.
Finally, $R\ge u_{m,r}(\beta)O$ and $R\le O$ give the two comparisons involving $\alpha_M$.
\end{proof}

\begin{corollary}\label{cor:capacity}
For $U_{r,n}$ we have $m=n$. Write $Z\sim\Bin(n,p)$ and $\sigma_{n,r}=\tfrac12\sqrt{(1-r/n)/r}$. Then
\begin{equation}\label{eq:capacity}
 (1-\sigma_{n,r})\,\frac rD
 \ \le\ \frac{\E\min\{r,Z\}}D
 \ \le\ C_{U_{r,n}}(\beta)\ \le\ \frac rD .
\end{equation}
\end{corollary}
\begin{proof}
The marked set has rank $\min\{r,Z\}$. Because $p\ge r/n$, we can generate $Z$ and $Z_0\sim\Bin(n,r/n)$ from the same uniform draws so that $Z\ge Z_0$. The variable $Z_0-r$ has mean zero, so its positive and negative parts have equal expectations. Hence
\[
 \E\pos{r-Z}\le\E\pos{r-Z_0}
 =\tfrac12\E|Z_0-r|\le\tfrac12\sqrt{r(1-r/n)} .
\]
The last inequality uses the variance of $Z_0$. Substituting the shortage bound in Theorem~\ref{th:rank} gives the claim.
\end{proof}

The expected shortage is at most of order $\sqrt r$. Thus $C_{n,r}(\beta)/u_{n,r}(\beta)\to1$ uniformly over $n\ge r$ and $\beta$ as $r\to\infty$. For fixed $r$ at $\beta=1$ the number of marks instead has a Poisson limit of mean $r$. The limiting lower bound is $1-e^{-r}r^r/r!$, the correlation-gap bound for the uniform matroid \cite{Yan11}.

If $D>r$, the relative shortage is at most the probability of fewer than $r$ marks. Hence
\[
 0\le1-C_{U_{r,n}}(\beta)/u_{n,r}(\beta)
 \le\Prob(Z<r)\le \exp\!\left(-\frac{(1-\beta)^2(n-r)^2}{2D}\right).
\]

For fixed $r$ and $\beta<1$ the preceding estimate gives $nC_{n,r}(\beta)\to r/(1-\beta)$.
For a general matroid, \eqref{eq:rank} gives
$C_M(\beta)/u_{m,r}(\beta)\to1$ whenever
$\E[r-\rk_M(B_p)]=o(r)$. Growing rank alone does not suffice.
Suppose the seller may make one sale in each of $r$ disjoint blocks
of $k$ dates each. Under i.i.d.\ offers the blocks can be treated
separately even when their dates are interleaved. Thus
$C_M(\beta)=C_{k,1}(\beta)$, $\alpha_M=\alpha_{k,1}$ and
$u_{rk,r}(\beta)=u_{k,1}(\beta)$. For $k=2$ and $2/3<\beta<1$,
the ratio stays strictly below both bounds for every $r$
(Proposition~\ref{prop:two}).

\subsection{Comparing offer laws}\label{sec:capping}

When the current element is feasible, let $A$ be the sophisticated seller's expected continuation reward after rejection and $B$ the corresponding reward after acceptance. Independence makes $d=A-B$ known before the draw. The seller accepts if $X\ge\beta d$, so his expected reward is $B+h_\beta(d)$, where
\[
 h_\beta(d)=\E\!\left[X\ind_{\{X\ge\beta d\}}+d\ind_{\{X<\beta d\}}\right].
\]
With the continuation rewards $A$ and $B$ held fixed, the committed update for a nonnegative integrable offer $Y$ is $B+\Phi_Y(d)$, where $\Phi_Y(d)=\E\max\{Y,d\}$. For $Y=X$ the one-step loss from present bias is
\[
 \ell_\beta(d)=\Phi_X(d)-h_\beta(d)=\E[(d-X)\ind_{\{\beta d\le X<d\}}].
\]

Increasing $B$ can lower the sophisticated seller's reward. Fix
$0<\beta<1$ and an offer $0<x<\beta A$. As $B$ rises to $A-x/\beta$
from below, the seller switches from waiting to selling. His reward
drops from $A$ to $A-(1-\beta)x/\beta$. An atom at $x$ can therefore
make $B+h_\beta(A-B)$ jump down. In the lower comparison we first
change the continuation after rejection. We change the one after
acceptance only once we have passed to the committed update.

\begin{lemma}[Comparison with committed offers]\label{lem:comparison}
Fix an ordered matroid $M$ and write $P=P_M(X)$. Each offer law is sampled independently across dates.
\begin{enumerate}
\item If $\E Y\le\E X$ and $\Phi_Y(d)\le h_\beta(d)$ for $0\le d\le\min\{\operatorname{ess\,sup}Y,P\}$, then $O_M(Y)\le R_M^\beta(X)$.
\item If $\E Y\ge\E X$ and $\Phi_Y(d)\ge h_\beta(d)$ for all $d\ge0$, then $O_M(Y)\ge R_M^\beta(X)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The identity $h_\beta(d)=\E X+\E[(d-X)\ind_{\{X<\beta d\}}]$ shows that $h_\beta$ is nondecreasing in $d$. For each realization the last integrand is nondecreasing, including at indifference. The committed update $\E\max\{Y+B,A\}$ is nondecreasing in both continuations. For $d<0$ we have $h_\beta(d)=\E X$ and $\Phi_Y(d)=\E Y$.

Let $a,b$ be the committed continuations on $Y$ after declining and accepting the current element $e$. The matroid gives the bound
\[
 a-b\le \operatorname{ess\,sup}Y.
\]
To see it, run the optimal policy for deletion virtually while holding $e$. Copy its accepted elements until the first element $f$ whose addition would create a circuit with $e$, and skip $f$. The virtual set remains independent as it grows. Its union with $e$ can contain at most one circuit, so every later virtual selection can be copied after $f$ has been removed. On each realization the copied policy loses at most one offer.

For the lower bound assume inductively that $A\ge a$ and $B\ge b$. Here $A$ is a continuation on the original law $X$. Every selection available in that continuation is feasible for the original prophet, and independence leaves the future offer law unchanged after any history. Thus $a\le A\le P$. At $d=a-B$ we have $d\le a-b$ and $d\le P$. For $d<0$ the means give the required comparison. For $d\ge0$ the first hypothesis applies. Consequently
\[
 B+h_\beta(A-B)\ \ge\ B+h_\beta(a-B)\ \ge\
 \E\max\{Y+B,a\}\ \ge\ \E\max\{Y+b,a\}.
\]
For the upper bound assume $A\le a$ and $B\le b$. The scalar inequality at $A-B$ bounds the sophisticated reward by $\E\max\{Y+B,A\}$, which is at most $\E\max\{Y+b,a\}$. Both inductions start at zero and skip infeasible elements.
\end{proof}

\begin{corollary}[Capping]\label{cor:cap}
Let $Y=X\wedge t$ for $t\ge0$, and write $c=\E(X-t)_+$. If $c\ge\ell_\beta(d)$ for $0\le d\le\min\{t,P_M(X)\}$, then $R_M^\beta(X)\ge O_M(Y)$.
\end{corollary}
\begin{proof}
For $d\le t$, $\Phi_X(d)-\Phi_Y(d)=c$. The removed upper tail covers the loss $\ell_\beta(d)$ at every required continuation, so Lemma~\ref{lem:comparison} applies.
\end{proof}

The committed seller in the next lemma reserves a short final sample and runs an optimal rule for the excesses $(Y-b)_+$ on the earlier draws. He chooses $b$ so that, with high probability, the final sample contains at least $r$ capped offers worth $b$ or more. On that event he can fill every remaining slot at or above $b$.

\begin{lemma}\label{lem:critical}
Fix $r$ and $K<\infty$. Uniformly over $\epsilon=1-\beta$ with $n\epsilon\le K$,
\begin{equation}\label{eq:bounded}
 C_{n,r}(\beta)\ \ge\
 \min\!\left\{\alpha_{n,r},\,\frac{r}{r+n\epsilon}\right\}
 -O_{r,K}\!\left(\sqrt{\frac{\log n}{n}}\right).
\end{equation}
\end{lemma}
\begin{proof}
The case $\epsilon=0$ is immediate. Rescale offers so $P_{n,r}(X)=1$. Take $q=\sqrt{(\log n)/n}$ and choose an upper quantile $a$ satisfying
$\Prob(X\ge a)\ge q$ and $\Prob(X>a)\le q$.
For all sufficiently large $n$ we have $\beta\ge1/2$ and $a\le2$, since $1\ge a[1-(1-q)^n]$.

For $0\le d\le a/\beta$, $\ell_\beta(d)\le\epsilon a/\beta$.
For $a/\beta<d\le1$ a loss requires $X>a$ and is at most $\epsilon d$, giving $\ell_\beta(d)\le\epsilon q$.
For $d<0$ the loss vanishes. Set $c=\epsilon\max\{a/\beta,q\}$. With $\mu=\E X$ we have $\mu\ge qa$ and $\mu\ge1/n$, so
\[
 c/\mu\le \epsilon/(\beta q)+n\epsilon q=o(1).
\]
Continuity of $L_X$ and $L_X(0)=\mu$ give a finite $t\ge0$ with $L_X(t)=c$.
Corollary~\ref{cor:cap} gives $R_{n,r}(X)\ge O_{n,r}(Y)$, where $Y=X\wedge t$.

Put $b=\min\{a,t\}$ and $Z=(Y-b)_+$. If $t<a$, then $c\ge(a-t)\Prob(X\ge a)\ge(a-t)q$.
Consequently $a-b\le c/q=O_K(1/(nq))=O_K(q)$ and $\Prob(Y\ge b)\ge q$. In particular
\begin{equation}\label{eq:tailcost}
 nc\le n\epsilon b+O_K(q).
\end{equation}
Indeed, $\max\{a/\beta,q\}\le b+(a-b)+a\epsilon/\beta+q$.
On each realization the top $r$ offers of $X$ contribute at most $rb$, plus the top $r$ rewards of $Z$, plus the sum of all excesses above $t$. Hence
\begin{equation}\label{eq:excess}
 P_{n,r}(Z)\ge (1-rb-nc)_+ .
\end{equation}

For large $n$, reserve the last $m=\lceil16nq\rceil<n-r$ offers. On the first $n-m$ draws, run an optimal $r$-unit policy for $Z$, choosing to reject zero rewards. Every acceptance earns $b+Z$ on the actual capped offer.
In the last $m$ draws take offers of at least $b$ until all slots are used.
Whenever this final sample contains $r$ such offers, the rule earns a baseline payment $b$ on every slot.
For large $n$, $mq\ge16\log n\ge2r$. A binomial lower-tail bound gives $\Prob(\Bin(m,q)<r)\le e^{-mq/8}\le n^{-2}$. It follows that
\[
 O_{n,r}(Y)\ \ge\ rb[1-\Prob(\Bin(m,q)<r)]+O_{n-m,r}(Z).
\]
Moreover $O_{n-m,r}(Z)\ge(1-m/n)O_{n,r}(Z)$. Insert $m$ independently simulated draws into uniformly chosen positions of an $n$-step policy, execute its decisions, and collect only its selected real draws.
The resulting sequence is i.i.d.\ and independent of the set of simulated positions. Each selected reward is therefore real with probability $1-m/n$, and the real selections are feasible.

Now $O_{n,r}(Z)\ge\alpha_{n,r}P_{n,r}(Z)$, including when $Z$ vanishes identically. Since $b\le2$, $P_{n,r}(Z)\le1$, and $m/n=O(q)$, we obtain, with $x=rb$,
\begin{equation}\label{eq:baseline}
 R_{n,r}(X)\ge O_{n,r}(Y)
 \ge x+\alpha_{n,r}P_{n,r}(Z)-O_r(q).
\end{equation}
Substituting \eqref{eq:tailcost} and \eqref{eq:excess} gives
\[
 R_{n,r}(X)\ge
 x+\alpha_{n,r}\bigl(1-(1+n\epsilon/r)x\bigr)_+ -O_{r,K}(q).
\]
The expression before the error is piecewise linear in $x\ge0$. Its minimum is attained at $0$ or $r/(r+n\epsilon)$, proving \eqref{eq:bounded}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:multi-envelope}]
Put $\lambda=\min\{\alpha_{n,r},u_{n,r}(\beta)\}$, so that
$C_{n,r}(\beta)\le\lambda\le u_{n,r}(\beta)$. If $r\to\infty$,
\eqref{eq:capacity} gives $C_{n,r}/u_{n,r}\to1$. The same holds for
fixed $r$ and $n(1-\beta)\to\infty$, since the binomial mean $D$
then tends to infinity and $\Prob(Z<r)\to0$.

For fixed $r$ and bounded $n\epsilon$, $r/(r+n\epsilon)$ differs from
$u_{n,r}(\beta)$ by at most $\epsilon$. Also $\alpha_{n,r}\ge1/2$
by \eqref{eq:capacity} at $\beta=1$. Thus $\lambda$ stays bounded
away from zero and Lemma~\ref{lem:critical} gives
$C_{n,r}/\lambda\to1$. Every sequence with $n\to\infty$ has a
subsequence in one of these three cases. This rules out a sequence
along which the relative error stays bounded away from zero.
\end{proof}

\subsection{Which loss vanishes?}\label{sec:extremal}

To prove \eqref{eq:separation} we need a property of the laws on
which the committed seller himself comes close to his worst-case
ratio. Once the prophet's reward is normalized, offers above any
fixed positive level must be rare. We will use the same observation
for the naive seller in Section~\ref{sec:naive-prophet}.

\begin{lemma}\label{lem:rare}
Fix $r$. Suppose the i.i.d.\ offers have law $F_n$, with $P_{n,r}\to
p_0\in(0,\infty)$ and $O_{n,r}/P_{n,r}\to\alpha_{*,r}<1$. For every
fixed $a>0$, the expected number of offers of at least $a$ stays
bounded. For some $a>0$ this expectation also stays bounded away
from zero.
\end{lemma}

\begin{proof}
Put $p=\Prob(X\ge a)$ and $\alpha=\alpha_{*,r}$. If $np\to\infty$
along a subsequence, choose $m=o(n)$ with $mp\to\infty$. The last
$m$ offers then suffice to fill all $r$ slots at $a$ or more with
probability tending to one. Using the first $n-m$ offers for
$(X-a)_+$ as in Lemma~\ref{lem:critical} gives
\[
 O_{n,r}\ge ra+(1-m/n)\alpha_{n,r}(P_{n,r}-ra)-o(1).
\]
In the limit this gives $\alpha p_0\ge\alpha p_0+(1-\alpha)ra$,
a contradiction.

For the other assertion take $a$ such that $ra<(1-\alpha)p_0$.
Taking just the first offer of at least $a$ gives
\[
 O_{n,r}\ge(1-p)^{n-1}n\E[X\ind_{\{X\ge a\}}]
 \ge (1-p)^{n-1}(P_{n,r}-ra).
\]
Along a subsequence with $np\to0$ we would have
$\alpha p_0\ge p_0-ra$, again a contradiction.
\end{proof}

\begin{proof}[Proof of \eqref{eq:separation}]
Take any sequence with $(R/P)/C_{n,r}(\beta)\to1$. Normalize $P=1$
and fix any limit point of $(R/O,O/P)$. We show that one of its
coordinates is one. Along a subsequence realizing this limit point
we may take $r\to\infty$ or $r$ fixed. In the former case
$O/P\ge\alpha_{n,r}\to1$ by \eqref{eq:capacity} at $\beta=1$.
For fixed $r$ pass to a further subsequence with
$n\epsilon\to\theta\in[0,\infty]$, where $\epsilon=1-\beta$.
At $\theta=0$ Theorem~\ref{th:commit} gives
$R/O\to1$.

\emph{Recovering an excess with one sale.}
We will use the following observation twice. Suppose $W$ is a
nonnegative function of an offer, $n\E W=O(1)$ and
\[
             \Delta:=n\E W-P_{n,r}(W)\longrightarrow0 .
\]
A single sale in the first $n-m$ dates, with $m=o(n)$, can recover
$n\E W-o(1)$ in expected excess. Indeed, fix $0<\eta<1$ and choose
$a\ge0$ with $\Prob(W\ge a)\ge\eta/n$ and $\Prob(W>a)\le\eta/n$.
Of the excesses at least $a$ the prophet can collect at most $r$.
Hence
\[
  \Delta\ge a\,\E\pos{J-r},\qquad J\sim\Bin(n,\eta/n).
\]
Since $\Prob(J=r+1)$ has a positive limit, $a\to0$. Truncating each
excess at $a$ leaves at most $ra$ on the prophet's selections and
at most the uncollected excess elsewhere. Thus
$n\E(W\wedge a)\le ra+\Delta=o(1)$. Take the first offer with
$W>a$ among the first $n-m$ dates. Each date is reached with
probability at least $1-\eta$, independently of its offer. The
expected excess collected is at least
\[
 (1-\eta)(n-m)\E[W\ind_{\{W>a\}}]=(1-\eta)n\E W-o(1).
\]
Let $\eta\downarrow0$.

\emph{The case $\theta=\infty$.}
Put $D=\beta r+n\epsilon$. By \eqref{eq:multi-envelope} and the
relative hypothesis, $R\sim r/D$. Choose $\tau>0$ satisfying
$L_X(\beta\tau)=\epsilon\tau$. Such a $\tau$ exists since $L_X$ is
continuous, positive at zero and bounded, and $\epsilon>0$ eventually.
Let $Y$ pay $\tau$ with probability $\epsilon$ and zero otherwise.
For $0\le d\le\tau$,
\[
 h_\beta(d)\ge\beta d+L_X(\beta d)
             \ge\beta d+\epsilon\tau=\Phi_Y(d).
\]
The first inequality credits only $\beta d$ upon rejection. At $d=0$
we also get $\E X\ge\E Y$. Lemma~\ref{lem:comparison} therefore gives
\[
 R\ge O_{n,r}(Y)=\tau\,\E\min\{r,\Bin(n,\epsilon)\}
                 =(1-o(1))r\tau .
\]
On the other hand, with $W=(X-\beta\tau)_+$,
\[
  1\le \beta r\tau+P_{n,r}(W)
     \le\beta r\tau+n\E W=D\tau .
\]
It follows that $D\tau\to1$. Since $D\to\infty$, both $n\E W$ and
$P_{n,r}(W)$ tend to one. The one-sale argument with $m=0$ now gives
$O\to1$.

\emph{The case $0<\theta<\infty$.}
Write $\alpha=\alpha_{*,r}$ and $u=r/(r+\theta)$, so
$R\to\min\{\alpha,u\}$. Pass to a further subsequence along which
$x=rb$ in Lemma~\ref{lem:critical} converges to $x_0$. The last
inequality of its proof shows that $x_0$ minimizes
\[
                x\longmapsto x+\alpha(1-x/u)_+,\qquad x\ge0 .
\]
Thus $x_0=0$ if $\alpha<u$, $x_0=u$ if $u<\alpha$, and
$0\le x_0\le u$ if $\alpha=u$.

If $x_0=0$, then $nc\to0$ by \eqref{eq:tailcost}. A policy on $X$ loses at most $nc$ in expectation when its payments are capped. It can be simulated on $Y$ by sampling the original offer conditionally on the capped one at each date. Thus $O(X)-R(X)\le O(X)-O(Y)\le nc$, so $R/O\to1$ since $O\ge\alpha_{n,r}\ge1/2$.

If $x_0=u$, then \eqref{eq:baseline} gives $P_{n,r}(Z)\to0$. Write $W=(X-t)_+$ for the excess removed by capping. Since $X\le b+Z+W$, \eqref{eq:tailcost} gives
\[
 1\le x+P_{n,r}(Z)+P_{n,r}(W),\qquad
 P_{n,r}(W)\le n\E W=nc\le 1-u+o(1).
\]
Thus $n\E W\to1-u$ and $n\E W-P_{n,r}(W)\to0$. Reserve the last
$m$ dates of Lemma~\ref{lem:critical} and use the one-sale argument
on the preceding dates. Such a sale pays $t+W\ge b+W$. Filling
the remaining slots from the reserved dates gives at least $x-o(1)$
in expected baseline payments in addition to the excess. Hence
$O\to1$.

\emph{At the crossover.}
It remains to exclude $0<x_0<u$ when $\alpha=u$. In this case the
function minimized above is constant on $[0,u]$. We return to the
comparison with the capped offers.

Omitting the horizon and capacity subscripts, the proof of
Lemma~\ref{lem:critical} gives $P(Z)\ge1-x/u-o(1)$ and
\[
 \alpha+o(1)=R(X)\ge O(Y)\ge x+O(Z)-o(1)
                  \ge x+\alpha_{n,r}P(Z)-o(1).
\]
Since $\alpha=u$, the two ends of this chain have the same limit.
In particular
\begin{equation}\label{eq:interior}
 R(X)-O(Y)\to0,\qquad P(Z)\to 1-x_0/u>0,\qquad
 O(Z)/P(Z)\to\alpha<1 .
\end{equation}
We will use the last two limits to contradict the first.

By Lemma~\ref{lem:rare} applied to $Z$, there are $a,\eta>0$ such
that $p=\Prob(Z\ge a)\ge\eta/n$ for large $n$. In particular
$t\ge b+a$. We claim that with at least half the horizon left, an
extra slot on the capped offers is worth appreciably more than $b$.
More precisely, for some $\lambda\in(0,a]$ and $n/2\le k\le n$,
\begin{equation}\label{eq:extra-slot}
 d_k^*:=O_{k,r}(Y)-O_{k,r-1}(Y)\ge b+\lambda .
\end{equation}
Here and below values with zero slots are zero. Reserving the
$m=o(n)$ final dates of Lemma~\ref{lem:critical}, we get
$O_{k,r}(Y)\ge rb+O_{k,r}(Z)-o(1)$ uniformly in $k$, since
$m/k=o(1)$ and $O_{k,r}(Z)\le1$. Also
$O_{k,r-1}(Y)\le(r-1)b+O_{k,r-1}(Z)$. On $Z$ copy an optimal rule
for $r-1$ slots and take in addition the first offer of at least
$a$ which the rule passes up. Whenever at least $r$ such offers
occur, we earn at least $a$ more. This event has probability
bounded away from zero since $kp\ge\eta/2$. This proves
\eqref{eq:extra-slot}.

Let $D_k=R_{k,r}(X)-O_{k,r}(Y)$ and
$d_k=R_{k,r}(X)-R_{k,r-1}(X)$. The same cap works with fewer offers
or one fewer slot, since the prophet's reward on $X$ is then at most
one. Thus $D_k\ge0$ and $R_{k,r-1}(X)\ge O_{k,r-1}(Y)$. Comparing
the rewards from one more draw gives
\[
 d_k\le d_k^*+D_k,\qquad
 D_{k+1}-D_k=h_\beta(d_k)-d_k-L_Y(d_k^*).
\]
We use $L_Y(d)=\E(Y-d)_+$ also for $d<0$. If $d_k\le b+\lambda/2$, the scalar comparison in Corollary~\ref{cor:cap} gives
\[
 D_{k+1}-D_k\ge L_Y(d_k)-L_Y(d_k^*)
 \ge \tfrac12\lambda\Prob(Z\ge a)\ge \lambda\eta/(2n).
\]
Suppose instead $d_k>b+\lambda/2$. Since $d_k\le1$, taking an offer
prematurely requires $X>b+\lambda/4$ for large $n$. As $t\ge b+a$,
this implies $Z>\lambda/4$. The probability is $O(1/n)$ by
Lemma~\ref{lem:rare}, so $\ell_\beta(d_k)=O(n^{-2})$. By
Lemma~\ref{lem:comparison}, $d_k^*\le t$. Hence
\[
 L_X(d_k)\ge L_X(d_k^*)-D_k\Prob(X>d_k^*)
             \ge L_Y(d_k^*)+c-O(D_k/n).
\]
Now $h_\beta(d_k)-d_k=L_X(d_k)-\ell_\beta(d_k)$. The cap removes
$c\ge(1-\beta)b$ in expectation and $\liminf nc\ge\theta x_0/r>0$.
In either case there are constants $c_1,c_2>0$ such that for
$n/2\le k<n$,
\[
 D_{k+1}\ge (1-c_1/n)D_k+c_2/n.
\]
Iteration yields $\liminf D_n>0$, contradicting \eqref{eq:interior}.
\end{proof}

At $\theta=\theta_r$, laws with $O/P\to\alpha_{*,r}$ give
$(R/O,O/P)\to(1,\alpha_{*,r})$ by \eqref{eq:multi-envelope}.
Choosing the two-point laws of Theorem~\ref{th:commit} to approach
$u_{n,r}(\beta_n)$ gives $(R/O,O/P)\to(\alpha_{*,r},1)$.

Relative approximation in \eqref{eq:separation} is essential. Take
one unit, $\beta=0$ and the classical laws of Lemma~\ref{lem:classical-law}
in Appendix~\ref{app:naive-prophet}. They have $O=1$,
$O/P\to\alpha_{*,1}<1$ and $\E X\to0$. The seller takes the
first offer, so $R/P-C_{n,1}(0)\to0$ but $R/O\to0$. Both losses
persist.

\subsection{The largest error for one sale}\label{sec:stopping}

For one unit, write $v_k$ and $o_k$ for the sophisticated and committed stopping values with $k$ offers left, and $P_n=\E\max_{i\le n}X_i$. Omitting the capacity subscript, put
\[
 C_n(\beta)=\inf_F v_n/P_n,\qquad \alpha_n=\inf_F o_n/P_n,\qquad
 u_n(\beta)=u_{n,1}(\beta)=\frac1{1+(n-1)(1-\beta)}.
\]

For $n\ge2$ the two upper bounds $\alpha_n$ and $u_n(\beta)$ coincide at
\[
 \beta_n^\circ=1-\frac{\alpha_n^{-1}-1}{n-1}.
\]
Two offer values suffice to approach $u_n(\beta)$. Do they suffice
for the prophet comparison as long as $u_n(\beta)\le\alpha_n$?
For $n=2$ the two upper bounds agree at $\beta_2^\circ=2\sqrt{2}-2$,
but already for $\beta>2/3$ three offer values give a strictly smaller
ratio than two (Proposition~\ref{prop:two}).

\begin{theorem}[One sale]\label{th:stopping}
For $n\ge2$ the relative error
\[
 E_n(\beta)=1-\frac{C_n(\beta)}{\min\{\alpha_n,u_n(\beta)\}}
\]
has a unique maximum at $\beta_n^\circ$. In particular,
\begin{equation}\label{eq:envelope}
 \max_{0\le\beta\le1} E_n(\beta)
     =1-\frac{C_n(\beta_n^\circ)}{\alpha_n}
     \sim \frac{\alpha_*\kappa}{n^2},
\end{equation}
where $\alpha_*=\lim_n\alpha_n$ and $\kappa\simeq0.39759$ is given
in \eqref{eq:leading-constant}.

The function $C_n$ is strictly increasing on $[0,1]$, so
$C_n(\beta)<\alpha_n$ for every $\beta<1$. There is a
$\widehat\beta_n\in(0,\beta_n^\circ)$ such that $C_n(\beta)=u_n(\beta)$
exactly for $0\le\beta\le\widehat\beta_n$. With $K_n=1/\alpha_n$,
we have
\begin{equation}\label{eq:cutoff-limit}
 n^3(\beta_n^\circ-\widehat\beta_n)\longrightarrow\kappa,\qquad
 n^2\left(\frac{1}{C_n(\beta_n^\circ)}-K_n\right)
 \longrightarrow\kappa .
\end{equation}
\end{theorem}

The two-point example is thus sharp until shortly before the two
bounds cross. In particular, if $n(1-\beta_n)\to\infty$, then
$C_n(\beta_n)=u_n(\beta_n)$ for all sufficiently large $n$.
In Appendix~\ref{app:finite} we fix the probabilities of falling
between successive acceptance thresholds and maximize the prophet's
reward. Moving an offer up to a threshold from just below it may
change the seller's reward discontinuously. We therefore keep track
of the probability strictly below each threshold as well as the
average distribution function on each interval.

For fixed $r\ge2$ the rate in \eqref{eq:multi-envelope} remains open.
With one unit the seller's continuation value increases with the
horizon. With several units it is the difference of two continuation
values that determines whether he sells.

\section{When both losses persist}\label{sec:both}

The conclusion of \eqref{eq:separation} uses both the common offer
law and the seller's correct forecast of his future choices. We
consider one sale and change each assumption in turn.

\subsection{Independent offers with a common mean}\label{sec:independent}

Let $C_n^{\rm ind}(\beta)$ be the infimum of $R/P$ for one unit over independent offers with a common positive mean. Theorem~\ref{th:independent} in Appendix~\ref{app:dependent} gives $C_n^{\rm ind}(\beta)=(1+O(1/n))(1-\beta/2)u_n(\beta)$ uniformly in $\beta$. In particular,
\[
 n(1-\beta_n)\to\theta<\infty
 \quad\Longrightarrow\quad
 C_n^{\rm ind}(\beta_n)\longrightarrow \frac{1}{2(1+\theta)} .
\]
This is the product of the limiting commitment guarantee and the classical independent-offer guarantee of $1/2$ \cite{KS78}.

For example, take $n\ge3$ and $\beta=(n-2)/(n-1)$. For $1\le i\le n-2$, let $t_i=1+(i-1)/(n-1)$. Offer $i$ pays $t_i$ with probability $1/t_i$ and zero otherwise.
Each of the last two offers pays $H>2$ with probability $1/H$ and zero otherwise. All offers have mean one. Let $V_i$ be sophisticated welfare starting at date $i$. Since $V_{n-1}\le2$, backward induction gives
\[
 \beta V_{i+1}\le t_i,\qquad
 V_i=1+(1-1/t_i)V_{i+1}\le1+\frac{i-1}{n-2}
 \qquad (i\le n-2).
\]
The seller takes the first offer of one. A committed seller can wait for the last two draws and earn $2-1/H$, while Theorem~\ref{th:commit} gives $O\le2$. Conditioning on the $j$th draw shows that the expected maximum of the first $j$ offers is $1+(j-1)/n$ for $1\le j\le n-2$. Thus $P=2-1/H+(1-1/H)^2(2-3/n)$. For fixed $n$, as $H\to\infty$,
\[
 R=1,\qquad O\to2,\qquad P\to4-3/n.
\]
Letting $n$ grow gives $R/O\to1/2$ and $O/P\to1/2$ on the same
sequence of laws. Their product tends to $1/4$. For i.i.d.\ offers at
the same $\beta$, the worst-case share tends to $1/2$ by
\eqref{eq:multi-curve}.

\subsection{One sale without sophistication}\label{sec:naive-prophet}

Return to i.i.d.\ offers. A fully naive seller expects his future
selves to follow the optimal committed rule. Lemma~\ref{lem:bounds}
gives $N/O\ge\beta$. Thus whenever $\beta_n\to1$, including the
regime of the preceding example, the commitment loss vanishes
uniformly over offer laws.

We now fix $0<\beta<1$. The sophisticated seller's worst-case share
of the prophet's reward tends to zero. The naive seller's worst-case
share of the committed reward tends to $\beta$
(Theorem~\ref{th:naive}). Does his worst-case share of the prophet's
reward tend to the product $\beta\alpha_*$ or to the smaller of
$\beta$ and $\alpha_*$?

\begin{theorem}[One sale with a fully naive seller]\label{th:naive-prophet}
Put $C_n^N(\beta)=\inf_F N_{n,1}/P_n$. For $0<\beta<1$ the limit
$C_*^N(\beta)=\lim_{n\to\infty} C_n^N(\beta)$ exists and satisfies
\begin{equation}\label{eq:naive-prophet}
 \beta\alpha_*<C_*^N(\beta)<
 \min\left\{\alpha_*,\frac{\beta\alpha_*}{1-\beta+\beta\alpha_*}\right\}.
\end{equation}
If we restrict the infimum to laws under which the naive seller takes the first offer with probability one, the limit is $\beta\alpha_* /(1-\beta+\beta\alpha_*)$.
\end{theorem}

The lower bound rules out laws on which both ratios approach their
separate worst cases. The upper bound is strictly below both $\beta$
and $\alpha_*$. Hence both losses stay bounded away from zero along
every sequence approaching the joint worst case.

To see why taking the first offer enters the comparison, add $b$ to
each offer. The committed seller can always sell at the last date.
Hence the value of waiting increases by $b$ and the naive seller's
cutoff by only $\beta b$. If $o_n=1$, adding $b=\beta/(1-\beta)$
makes the naive seller take the first offer. If also $P_n\to1/\alpha_*$
and the mean of a single draw tends to zero, his share tends to the
second term on the right of \eqref{eq:naive-prophet}.

The proof in Appendix~\ref{app:naive-prophet} makes the seller wait
for this payment. We keep only a small upper fraction of the offers,
add a little less than $b$ to each of them and replace the rest by
zero. The seller still takes the first positive offer. The chance
that he has to wait for it reduces his cutoff enough to allow a
strictly smaller ratio.

Appendix~\ref{app:naive-prophet} gives a three-value example in
which the seller takes the first positive offer and earns a smaller
share than is possible if he takes the first offer for sure.
What is the exact value of $C_*^N(\beta)$? For which $\beta$, if
any, can we approach it with laws on which the seller takes the
first strictly positive offer?

\section{Which seller earns more?}\label{sec:beliefs}

With one unit, the naive seller may turn down an offer that the
sophisticated seller takes. With two units the same optimism can make
him more inclined to sell. Suppose that after the current offer there
are two more. If he waits he can take both. If he sells he must
choose between them. By overestimating how well he will make that
choice he underestimates the cost of selling now.

\subsection{One sale or one rejection}

A circuit of a matroid is a minimal set of offers the seller cannot
accept together. A cocircuit is a minimal set from which he must
take at least one offer to fill a basis. For one unit, all circuits
have size at most two. If the seller can take all but one offer,
all cocircuits have size at most two. The next theorem shows how
these two conditions determine the welfare comparison.

Each self has present-bias factor $\beta$ and expects future selves to follow the sophisticated policy with factor $\widehat\beta\in[\beta,1]$. The geometric discount factor $\delta$ is the same in the forecast and in actual play. Let $W_M(\beta,\widehat\beta)$ denote the resulting welfare. Correct forecasts give $W_M(\beta,\beta)=R_M^{\beta,\delta}$, and the fully naive forecast gives $W_M(\beta,1)=N_M^{\beta,\delta}$.

\begin{samepage}
\begin{theorem}[Welfare and beliefs]\label{th:structure}
Let $M$ be any finite matroid. The comparisons below are required for every order, every known exogenous joint law of nonnegative integrable offers, and every discount factor $\delta$.
\begin{enumerate}
\item Each of the following properties holds if and only if every circuit of $M$ has size at most two.
\begin{enumerate}
\item Naive welfare is at least sophisticated welfare for all $\beta$.
\item Sophisticated welfare is nondecreasing in $\beta$.
\item Welfare $W_M(\beta,\widehat\beta)$ is nondecreasing in each parameter on $0\le\beta\le\widehat\beta\le1$.
\end{enumerate}
\item Sophisticated welfare is at least naive welfare for all $\beta$ if and only if every cocircuit of $M$ has size at most two.
\end{enumerate}
Deterministic offers and $\delta=1$ suffice to test necessity in both parts.
\end{theorem}
\end{samepage}

\begin{proof}
If every circuit has size at most two, a set is independent exactly when it avoids loops and contains at most one element from each parallel class. Thus $M$ is a direct sum of loops and rank-one blocks $U_{1,k}$. In a direct sum, feasibility is decided separately within each block. The cocircuits of $M$ are the circuits of $M^*$, so in part~2 the same decomposition holds for $M^*$. Dualizing gives coloops and blocks $U_{k-1,k}$, including loops for $k=1$.

A decision in one block leaves feasibility in the others unchanged. Since the seller sees the same offers under either choice, backward induction shows that the conditional rewards from the other blocks cancel in his comparison. We condition throughout on the full history, including offers at loops, and work in date-one units as in Section~\ref{sec:commit}. At a loop rejection is forced. At a coloop all sellers accept.

\emph{Choosing one acceptance.}
In a rank-one block, first consider two sophisticated sellers with parameters $\gamma_1\le\gamma_2$. Let $S_i$ be seller $i$'s expected block reward after declining the current offer $y$. Inductively $S_1\le S_2$, so the cutoffs are ordered as $\gamma_1 S_1\le\gamma_2 S_2$. If only the second seller waits, he earns $S_2\ge\gamma_2 S_2>y$. When both wait the comparison follows by induction. Thus the sophisticated continuation at every history is nondecreasing in its parameter.

For a seller with beliefs $(\beta,\widehat\beta)$, write $\widehat R$ for the conditional expected reward of the policy he predicts and $W$ for the reward his actual selves deliver. At every continuation $W\ge\beta\widehat R$. To see this, let action $a$ pay $z_a\ge0$ and have predicted continuation $\widehat R_a$. Induction bounds the actual return from the chosen action below by $\max_a(z_a+\beta\widehat R_a)$. Evaluating this maximum at the predicted self's action gives at least $\beta\widehat R$. This argument also applies to a single block with the observations from all blocks retained.

Now the acceptance cutoff is $\beta\widehat R'$, where $\widehat R'$ is the predicted continuation after declining. It increases weakly with each parameter by the sophisticated comparison just proved. If only the seller with the higher parameters waits, his actual continuation is at least his cutoff and thus exceeds the current offer. If both wait, use induction. This proves the assertion about $W_M$ and gives both comparisons in part~1 by setting $\widehat\beta=\beta$ or $\widehat\beta=1$.

\emph{Choosing one omission.}
In a block $U_{k-1,k}$ with $k\ge2$, a single rejection leaves all remaining offers in the block feasible. Until that rejection, it is equivalent to minimize the payment forgone. If the current offer is accepted, let $c_O,c_R,c_N$ be the committed, sophisticated and naive expected future omission costs. The optimum gives $c_O\le c_R$, and assume inductively $c_R\le c_N$. Rejecting now costs $y$. The naive self rejects when $y<\beta c_O$ and the sophisticated self when $y<\beta c_R$. If only the sophisticated self rejects, his cost is $y<\beta c_R\le c_N$. When both accept use the induction hypothesis, and when both reject their costs agree. The last omission is forced if every preceding offer was taken. Sophisticated play therefore forgoes weakly less reward.

\emph{Three increasing offers.}
Take $0<y<z$ and choose the first offer $x$ with $y^2/z<x<y$. Let $\beta_-$ and $\beta_+$ lie just below and just above $y/z$, close enough that
\[
 \beta_+ y<x<\beta_-z.
\]
With one slot at the second date, either type takes $y$ at $\beta_-$ and waits for $z$ at $\beta_+$. At the first date, a sophisticated seller with one slot and parameter $\beta_-$ correctly expects $y$. He takes $x$. The naive seller expects $z$, waits, and earns $y>x$.

Give the same sellers two slots. Passing up $x$ secures both $y$ and $z$. Accepting $x$ leaves one slot, which the naive seller expects to use on $z$ and the sophisticated seller at $\beta_-$ knows he will use on $y$. The naive first cutoff is therefore $\beta_-y$ and the sophisticated cutoff is $\beta_-z$. The naive seller earns $x+y$, while the sophisticated seller earns $y+z$. Raising the sophisticated seller's parameter to $\beta_+$ makes him wait for $z$ in the one-slot continuation. His first cutoff falls to $\beta_+y$, he accepts $x$, and his welfare falls to $x+z$. All choices at which these comparisons turn are strict. Part~1(c) implies part~1(b), since coordinatewise monotonicity makes the diagonal welfare $W_M(\beta,\beta)=R_M^{\beta,\delta}$ nondecreasing in $\beta$.

\emph{Embedding the three offers.}
If a circuit has at least three elements, contract all but three of its elements and restrict to the remaining three. This gives $U_{2,3}$. If a cocircuit has at least three elements, contract a basis of its complementary hyperplane. Each element of the cocircuit is a nonloop in the resulting rank-one matroid, so restricting to any three of them gives $U_{1,3}$.

In either case, take $\delta=1$. Present the contracted elements first at a common reward $H>x+y+z$, then present $x,y,z$ and give all other elements reward zero at the end. If $k$ prefix offers remain after the current one, accepting it leaves all $k$ jointly feasible. Eager play collects $kH$ from them, so the optimal continuation is worth at least $kH$, as is the sophisticated continuation by Lemma~\ref{lem:bounds}. After rejection, the remaining offers are worth at most $kH+x+y+z$ in total. Under either forecast the acceptance cutoff is therefore at most $\beta(x+y+z)<H$, so every prefix offer is strictly accepted. The two-slot example then disproves each property in part~1 for a circuit of size at least three, and the one-slot example disproves the ordering in part~2 for a cocircuit of size at least three.
\end{proof}

Outside both classes, either seller can earn strictly more on a deterministic instance. The matroids on which their welfare agrees on every instance are the direct sums of loops, coloops and parallel pairs $U_{1,2}$. The strict two-slot comparisons also occur with i.i.d.\ offers, as shown in Appendix~\ref{app:naive-commit}.

\subsection{A fixed offer law}\label{sec:fixed-law}

How far apart can the two sellers' rewards be if we keep the offer
distribution fixed as the horizon grows? For a mean-one exponential
offer the conditional mean above a cutoff $z\ge0$ is $z+1$.
If selling costs $d\ge0$ in future rewards, the sophisticated seller
uses cutoff $\beta d$. A sale then earns more than waiting in
conditional expectation precisely when $(1-\beta)d<1$.

\begin{samepage}
\begin{theorem}[Exponential offers]\label{th:fixed-exponential}
Let $\delta=1$ and suppose the $n$ offers for $r$ interchangeable
units are independent mean-one exponentials. Put $L=\log(n/r)$.
As $n/r\to\infty$, uniformly in $\beta\in[0,1]$,
\begin{equation}\label{eq:exp-ratios}
 \frac{R_{n,r}}{P_{n,r}}
   =(1+o(1))\min\!\left\{1,\frac{1}{(1-\beta)L}\right\},
 \qquad
 \frac{N_{n,r}}{P_{n,r}}=\beta+o(1).
\end{equation}
At $\beta=1$ the reciprocal in the minimum is interpreted as $+\infty$. The committed ratio $O_{n,r}/P_{n,r}$ tends to one.
\end{theorem}
\end{samepage}

We prove the theorem in Appendix~\ref{app:fixed}, where we also
consider bounded and Pareto offers.

For example, take $1-\beta=1/\sqrt{\log(n/r)}$ as $n/r\to\infty$.
The naive seller earns asymptotically all of the prophet's reward.
The sophisticated seller earns a share asymptotic to
$1/\sqrt{\log(n/r)}$. Even as present bias vanishes, he loses
almost the entire reward. Commitment alone would recover it.

\paragraph{Acknowledgment.}
The author used OpenAI's Codex to help prove the strict monotonicity
of $C_n$ in Theorem~\ref{th:stopping}, develop and check other
arguments, and revise the manuscript.

\appendix
\setlength{\abovedisplayskip}{9pt plus 2pt minus 4pt}
\setlength{\belowdisplayskip}{9pt plus 2pt minus 4pt}

\section{Finite-horizon bounds for one sale}\label{app:finite}

Throughout this appendix the offers are i.i.d., $\delta=1$, and the seller has one unit. Put $\epsilon=1-\beta$ and define
\[
 L(v)=\E\pos{X-v},\quad G(v)=v+L(v),\quad
 \ell(v)=\E[(v-X)\ind_{\{\beta v\le X<v\}}].
\]
For a fixed continuation reward $v$, choosing the larger of $X$ and $v$ gives expected reward $G(v)$.
The sophisticated seller takes $X$ whenever $X\ge\beta v$, so his expected reward at the same continuation is $G(v)-\ell(v)$.
On the last offer $o_1=v_1=\mu$. Using each seller's own continuation value gives
\begin{equation}\label{eq:rec}
 o_{k+1}=G(o_k),\qquad v_{k+1}=G(v_k)-\ell(v_k).
\end{equation}
The second recursion also gives $v_{k+1}=\mu+\E[(v_k-X)\ind_{\{X<\beta v_k\}}]$. For each $X$ the integrand is nondecreasing in $v_k$, with the strict inequality reflecting acceptance at a tie. Since $v_2\ge v_1$, induction gives $v_{k+1}\ge v_k$ at every horizon \cite{HS21}.

\subsection{Two offers}

\begin{proposition}\label{prop:two}
With two offers, sophisticated and fully naive sellers have the same prophet constant,
\[
 C_2(\beta)=C_2^N(\beta)=
 \begin{cases}
  (2-\beta)^{-1},&0\le\beta\le 2/3,\\[1mm]
  \tfrac12(1+\sqrt{1-1/(2\beta)}),&2/3\le\beta\le1 .
 \end{cases}
\]
\end{proposition}
\begin{proof}
Both types use the first-date threshold $\beta\mu$.
Normalize $\mu=1$.
For $\beta>0$, let $F$ be the offer CDF, $A=\int_0^\beta F(t)\,dt$, and $s=\Prob(X<\beta)$.
Then $A\le\beta s$ and $v_2=1+A+(1-\beta)s\ge1+A/\beta$.
On the prophet side, independence gives $P_2=1+\int_0^\infty F(t)(1-F(t))\,dt$.
On $0\le t\le\beta$, apply Jensen's inequality to the concave function $z\mapsto z(1-z)$ at the CDF values $z=F(t)$. On the tail, use $F(t)(1-F(t))\le1-F(t)$.
Since $\E\pos{X-\beta}=1-\beta+A$,
\[
 P_2\le 2-\beta+2A-A^2/\beta,\qquad
 \frac{v_2}{P_2}\ge\frac{1+u}{2-\beta+2\beta u-\beta u^2},\quad u=A/\beta .
\]
The derivative has the sign of $2-3\beta+2\beta u+\beta u^2$.
The minimum on $[0,1]$ is at $u=0$ for $\beta\le2/3$ and at $u=\sqrt{4-2/\beta}-1$ otherwise.

For either minimizer put mass $u$ at zero, mass $[1-\beta(1-u)]/(H-\beta)$ at $H$, and the remaining mass at $\beta$, taking $H$ sufficiently large.
This law has mean one, gives $v_2=1+u$, and its prophet value tends to $2-\beta+2\beta u-\beta u^2$ as $H\to\infty$.
For $0<\beta<1$ one can also approach this limit by moving the middle value slightly above $\beta$ and adjusting the probability of $H$ to preserve the mean.
At $\beta=0$ eager acceptance gives one and a mean-one offer in $\{0,H\}$ makes $P_2\to2$.
\end{proof}

\subsection{An exact finite-horizon optimization}\label{app:finite-opt}

Fix $n\ge2$, $0<\beta\le1$, and $\delta=1$, and normalize the mean to one. For given continuation values $v_k$, we seek a sharp upper bound on the prophet's expected reward. Spreading mass toward the endpoints of the intervals between cutoffs $\beta v_k$ can increase that reward \cite{HK82,MGLP25}.
Moving an atom from just below a cutoff onto it changes rejection to acceptance. The optimization therefore uses both the probability $s_k$ strictly below cutoff $k$ and the average CDF $f_j$ on each interval between consecutive cutoffs. Discrete laws play a related role for Heidhues and Strack \cite{HS21} in their study of observed stopping times.

\begin{theorem}\label{th:finiteopt}
Let $\mathcal K_n$ consist of $(f_0,\ldots,f_{n-2},s_1,\ldots,s_{n-1})$ satisfying
\[
 0\le f_0,\quad f_{i-1}\le s_i\le f_i\ (1\le i\le n-2),
 \quad f_{n-2}\le s_{n-1}\le1 .
\]
Starting with $v_0=A_0=0$ and $v_1=1$, set, for $1\le k<n$,
\begin{equation}\label{eq:finite-rec}
 \begin{aligned}
 d_{k-1}&=\beta(v_k-v_{k-1}), & A_k&=A_{k-1}+d_{k-1}f_{k-1},\\
 v_{k+1}&=1+A_k+(1-\beta)v_k s_k .
 \end{aligned}
\end{equation}
Put $\varphi_n(u)=u^n-nu+n-1$. Then
\begin{equation}\label{eq:program}
 C_n(\beta)=\min_{\mathcal K_n}\frac{v_n}{\overline P_n},
 \qquad \overline P_n=n-\sum_{j=0}^{n-2}d_j\varphi_n(f_j)\ge1 .
\end{equation}
The minimum may be taken over the $2^{n-2}$ choices
\[
 s_i\in\{f_{i-1},f_i\}\quad(1\le i\le n-2),\qquad s_{n-1}=f_{n-2},
\]
with $0\le f_0\le\cdots\le f_{n-2}\le1$. Each such value is approached by laws supported on at most $n+1$ points.
\end{theorem}

\begin{proof}
\emph{From an offer law to the program.}
For a law $F$, set $t_k=\beta v_k$, with $t_0=0$. From \eqref{eq:rec},
\begin{equation}\label{eq:strict-threshold}
 v_{k+1}=1+\E[(v_k-X)\ind_{\{X<t_k\}}]
        =1+\int_0^{t_k}F(t)\,dt+(1-\beta)v_k\Prob(X<t_k).
\end{equation}
If $v_2>1$, there is positive probability below $t_1$ and the update in \eqref{eq:strict-threshold} is strictly increasing for $v_k\ge1$.
Hence $t_1<\cdots<t_{n-1}$.
Define
\[
 s_k=\Prob(X<t_k),\qquad
 f_j=\frac1{d_j}\int_{t_j}^{t_{j+1}}F(t)\,dt,\qquad d_j=t_{j+1}-t_j .
\]
Monotonicity of $F$ gives the inequalities in $\mathcal K_n$ and \eqref{eq:strict-threshold} gives \eqref{eq:finite-rec}.
Let $h=\E\pos{X-t_{n-1}}=1-\sum_jd_j(1-f_j)$.
Jensen's inequality on each interval and $1-F^n\le n(1-F)$ on the tail give
\[
 P_n\le\sum_{j=0}^{n-2}d_j(1-f_j^n)+nh=\overline P_n .
\]
If $v_2=1$, then $\Prob(X<\beta)=0$ and $v_k=1$ for every $k$.
In this case $P_n\le\beta+n\E\pos{X-\beta}=n-(n-1)\beta$, the value of $\overline P_n$ at the zero vector.
In both cases the law's ratio bounds the corresponding program ratio from above.

\emph{Approximating the prophet bound at interior parameters.}
Suppose all inequalities in $\mathcal K_n$ are strict.
The recursion gives $v_1<v_2<\cdots<v_n$ by induction.
Put $s_0=0$.
In cell $[t_j,t_{j+1})$ prescribe a mass $q_j$ and unnormalized first moment $m_j$ by
\[
 q_j=s_{j+1}-s_j,\qquad
 m_j=t_{j+1}s_{j+1}-t_js_j-d_j f_j .
\]
Strict interlacing gives $t_jq_j<m_j<t_{j+1}q_j$.
For sufficiently small $e_j>0$, the two points $t_j,t_{j+1}-e_j$ can therefore carry mass $q_j$ with first moment $m_j$.
The remaining probability $q_*=1-s_{n-1}$ has required first moment $m_*=1-\sum_jm_j$.
Its excess over $t_{n-1}q_*$ is
\begin{equation}\label{eq:tail-mass}
 h=1-t_{n-1}+A_{n-1}
   =(v_n-v_{n-1})+(1-\beta)v_{n-1}(1-s_{n-1})>0 .
\end{equation}
Place mass $h/(H-t_{n-1})$ at a sufficiently large $H$ and the rest of $q_*$ at $t_{n-1}$.
The law has mean one.
Its cell masses and first moments give exactly the prescribed $s_k$ and integrals in \eqref{eq:strict-threshold}.
Thus its equilibrium values equal the prescribed $v_k$ for every choice of these sufficiently small $e_j$ and large $H$.

As the $e_j$ tend to zero, the CDF on the interior of $(t_j,t_{j+1})$ tends to $f_j$, making Jensen's inequality an equality in the limit.
On the tail the probability above $t_{n-1}$ is $h/(H-t_{n-1})$, so the integral of $1-F^n$ there tends to $nh$ as $H\to\infty$.
Hence $P_n\to\overline P_n$ at the specified continuation values.
In particular $\overline P_n\ge1$ at interior points.
All of \eqref{eq:finite-rec} and the expression for $\overline P_n$ are polynomial in the parameters.
Every boundary point is a limit of interior points, giving the same lower bound on its denominator and the same approximation of its ratio.
Compactness gives the minimum.

\emph{Reducing the support.}
Fix the $f_j$.
The $s_i$ range independently over intervals.
For fixed other coordinates, $v_k$ and $\overline P_n$ are affine in any one $s_i$, since \eqref{eq:finite-rec} is linear in the continuation data after the step where that $s_i$ first enters.
A ratio of affine functions with positive denominator attains its minimum on an interval at an endpoint.
The last coordinate appears only in the numerator, with nonnegative coefficient, so we may take $s_{n-1}=f_{n-2}$.
At $\beta=1$ all these choices coincide in value.

With three dates there is a single intermediate threshold $t_1=\beta$. Placing the mass $f_1-f_0$ at $t_1$ makes the seller accept it, while placing it just below $t_1$ makes him decline it. In the limit the two locations coincide, but the probability strictly below the threshold is $f_0$ or $f_1$, respectively. These are the two possible endpoint choices for $s_1$. For longer horizons the same choice can be made at each intermediate threshold.
By continuity take $0<f_0<\cdots<f_{n-2}<1$.
Put mass $f_0$ at zero.
For $1\le i\le n-2$, put mass $f_i-f_{i-1}$ at $t_i$ when $s_i=f_{i-1}$, and at $t_i-e_i$ when $s_i=f_i$.
Determine the locations in order.
Given total mean one, \eqref{eq:strict-threshold} determines $t_i$ from masses and moments below $t_{i-1}$.
Choose $e_i$ small enough that $t_i-e_i>t_{i-1}$.
The mass at zero guarantees strict increase of the continuation values.
After placing each atom compute the next threshold by the actual decision rule.
Split the final mass between $t_{n-1}$ and $H$ to enforce the unit mean.
The excess in \eqref{eq:tail-mass} stays positive for small displacements, since $f_0>0$ makes the limiting increments positive.
As the displacements tend to zero, induction gives the chosen endpoint values in \eqref{eq:finite-rec}, and taking $H\to\infty$ gives the specified prophet value.
The support consists of zero, $n-2$ intermediate atoms, the last threshold, and $H$.
\end{proof}

\subsection{Comparison with the classical stopping problem}\label{app:classical}

Fix $n\ge2$ and abbreviate $K=1/\alpha_n$, $D=1+(n-1)\epsilon$ and $\varphi=\varphi_n$. We work with the program in Theorem~\ref{th:finiteopt}. Write $\Delta_j=v_{j+1}-v_j$, so $\Delta_0=1$ and $v_i=\sum_{j<i}\Delta_j$. Set $s_0=0$. Subtracting successive equations in \eqref{eq:finite-rec} gives, for $0\le j\le n-2$,
\begin{equation}\label{eq:increment-excess}
 \begin{aligned}
 \Delta_{j+1}&=\beta f_j\Delta_j+\epsilon(v_{j+1}s_{j+1}-v_js_j)
             =f_j\Delta_j+e_{j+1},\\
 e_{j+1}&=\epsilon\big[v_{j+1}(s_{j+1}-f_j)+v_j(f_j-s_j)\big]\ge0 .
 \end{aligned}
\end{equation}
The sign follows from the interlacing in $\mathcal K_n$. At $\beta=1$ the increments are successive products of the $f_j$'s. Comparing with these products gives a range of $\beta$ for which the two-point example is sharp.

\begin{corollary}\label{cor:finite}
For $0<\beta\le1$,
\[
 C_n(\beta)\ge\min\left\{u_n(\beta),\frac{n-1}{n\beta}\alpha_n\right\}.
\]
In particular $C_n(\beta)=u_n(\beta)$ if $D\ge \beta nK/(n-1)$, including at $\beta=0$.
\end{corollary}
\begin{proof}
Put $p_0=1$ and $p_i=\prod_{j=1}^i f_j$ for $1\le i\le n-2$. By \eqref{eq:increment-excess}, $\Delta_1\ge f_0$ and $\Delta_j\ge\Delta_1p_{j-1}$ for $1\le j<n$. Since $\varphi\ge0$, separating the first interval in \eqref{eq:program} gives
\[
 \overline P_n
 \le D+\beta\Delta_1\left(n-\sum_{j=1}^{n-2}p_{j-1}\varphi(f_j)\right).
\]
The term in parentheses is the prophet objective in the classical program with coordinates $(f_1,\ldots,f_{n-2},1)$. The corresponding stopping value is $\sum_{i=0}^{n-2}p_i+p_{n-2}$. The final product is at most the average of $p_0,\ldots,p_{n-2}$, so
\begin{equation}\label{eq:first-interval}
 \overline P_n
 \le D+\frac{\beta nK}{n-1}\Delta_1\sum_{i=0}^{n-2}p_i
 \le D+\frac{\beta nK}{n-1}(v_n-1).
\end{equation}
Divide by $v_n\ge1$ and use the two-point upper bound. At $\beta=0$ eager acceptance gives $C_n(0)=1/n$.
\end{proof}

To measure the loss from departing from the classical optimum, put $b_n=0$, $b_{n-1}=K$ and compute backwards
\begin{equation}\label{eq:classical-backward}
 b_j=K+\min_{0\le f\le1}\{\varphi(f)+b_{j+1}f\}
 \qquad(0\le j\le n-2).
\end{equation}
At $\beta=1$, first allow the $f_j$ to vary independently in $[0,1]$. Then $b_0$ is the minimum of
\[
 K v_n+\sum_{j=0}^{n-2}\Delta_j\varphi(f_j)
 = n+Kv_n-\overline P_n .
\]
Indeed, $\Delta_{j+1}=f_j\Delta_j$, so for fixed $f_j$ the minimum cost from step $j$ onward is $\Delta_j(K+\varphi(f_j)+b_{j+1}f_j)$. The $b_j$ are nonincreasing in $j$, by induction from $b_{n-2}\ge b_{n-1}$. The minimizers $(1-b_{j+1}/n)_+^{1/(n-1)}$ therefore satisfy the order constraints of Theorem~\ref{th:finiteopt}. The minimum is unchanged when we impose these constraints. Since $K$ is the maximum of $\overline P_n/v_n$ at $\beta=1$, we obtain $b_0=n$.

Put
\[
 z_j=1-b_{j+1}/n,\qquad y_j=z_j^{1/(n-1)},\qquad
 H(z)=(n-1)z^{n/(n-1)} .
\]
In particular $z_{n-1}=y_{n-1}=1$. The excess over the minimum at step $j$ is
\begin{equation}\label{eq:classical-slack}
 G_j(f)=\varphi(f)+b_{j+1}f+K-b_j
       =f^n-nz_j f+H(z_j)\ge0,
 \qquad G_j(y_j)=0 .
\end{equation}
The formula also gives $G_{n-1}=\varphi$. Substituting $y_j$ in \eqref{eq:classical-backward} yields
\[
 b_j-b_{j+1}=K-1+nz_j-H(z_j)\in[K-1,K],
\]
since $nz-H(z)$ increases from zero to one on $[0,1]$. The same bounds hold for $b_{n-1}-b_n=K$. We have $K\ge1$, and equality is impossible since at $K=1$ the recursion \eqref{eq:classical-backward} stays strictly below $n$. Also $K\to\alpha_*^{-1}>1$ \cite{Kertz86}. Consequently, with absolute implied constants,
\begin{equation}\label{eq:classical-spacing}
 z_j\asymp (j+1)/n,\qquad
 \lambda_j:=z_{j+1}-z_j\asymp 1/n\quad(0\le j\le n-2).
\end{equation}

\begin{lemma}\label{lem:adjacent}
For every point of the program,
\begin{equation}\label{eq:adjacent}
 \overline P_n-Kv_n\le
 \sum_{j=0}^{n-2}
 \left\{\epsilon v_{j+1}\big[G_{j+1}(f_j)-G_j(f_j)\big]
               -\beta\Delta_j G_j(f_j)\right\}.
\end{equation}
Equality holds if $s_{j+1}=f_j$ for every $j$.
\end{lemma}
\begin{proof}
Multiplying \eqref{eq:classical-slack} by $\Delta_j$ and using \eqref{eq:increment-excess} gives, after telescoping,
\[
 \overline P_n-Kv_n
 =\sum_{j=0}^{n-2}\left[
 \epsilon\Delta_j\varphi(f_j)-\Delta_jG_j(f_j)-b_{j+1}e_{j+1}\right].
\]
Set $f_{n-1}=1$. In the sum of the $b_{j+1}e_{j+1}$ terms, the coefficient of $\epsilon v_{j+1}$ is
\[
 b_{j+1}(s_{j+1}-f_j)+b_{j+2}(f_{j+1}-s_{j+1})
 \ge b_{j+2}(f_{j+1}-f_j),
\]
with equality for $s_{j+1}=f_j$. Summing $\Delta_j\varphi(f_j)$ by parts and using $\varphi(1)=0$ now gives
\[
 \overline P_n-Kv_n
 \le\sum_{j=0}^{n-2}
 \left\{\epsilon v_{j+1}\big[G_{j+1}(f_j)-G_{j+1}(f_{j+1})\big]
             -\Delta_j G_j(f_j)\right\}.
\]
Shift the index in the second $G_{j+1}$ term and use $G_{n-1}(1)=0$ and $\Delta_j+\epsilon v_j=\beta\Delta_j+\epsilon v_{j+1}$.
\end{proof}

\subsection{The maximum error and the two-point cutoff}\label{app:cutoff}

\begin{proof}[Proof of the finite-horizon assertions of Theorem~\ref{th:stopping}]
We first show that $C_n$ is strictly increasing. Fix
$0\le\beta<\gamma\le1$ and consider the program at $\gamma$. We
claim that a minimizer can be chosen with $s_{n-1}=f_{n-2}<1$.
For $\gamma=1$ take $f_j=y_j$ and $s_{j+1}=f_j$.

Suppose $\gamma<1$. Choose a minimizer with $s_{n-1}=f_{n-2}$ as in
Theorem~\ref{th:finiteopt}. If $f_{n-2}=1$, let $j$ be the first
index with $f_j=1$. Replace every coordinate
equal to one by $1-t$ for small $t>0$. This preserves interlacing.
The values $A_j,v_j$ are unchanged and $v_{j+1}$ can only decrease.
For $j+1\le k<n$ the new recursion reads
\[
 v_{k+1}=1+A_j+(1-t)(v_k-\gamma v_j).
\]
Since $v_k-\gamma v_j\ge1-\gamma$, the final value $v_n$ falls by
at least $t(1-\gamma)$. In $\overline P_n$ the terms before $j$ are
unchanged and the others cost only $O(t^2)$, since
$\varphi(1-t)=O(t^2)$. This contradicts optimality.

Now take a sequence of mean-one laws approximating this minimizer
as in Theorem~\ref{th:finiteopt}. In the construction the last
threshold $T=\gamma v_{n-1}(\gamma)$ carries mass tending to
$1-s_{n-1}>0$, since the mass at $H$ tends to zero. For a fixed law
the continuation values are nondecreasing in both horizon and bias
factor by \eqref{eq:strict-threshold}. Thus every cutoff at $\beta$
is at most $\beta v_{n-1}(\gamma)\le T-(\gamma-\beta)$.
Replace each draw equal to $T$ by $T-a$ or $T+a$ with equal
probabilities, independently, where $a=(\gamma-\beta)/2$. At $\beta$
both values are always accepted, so induction leaves the seller's
expected reward unchanged. The prophet's expected reward increases
weakly conditional on the original draws, by convexity. When all $n$
draws equal $T$ the increase is $a(1-2^{1-n})>0$. This event has
probability bounded away from zero along the sequence. Thus for
some $c>0$ the modified laws give
\[
 C_n(\beta)\le \frac{v_n(\beta)}{P_n+c}
 \le\frac{n}{n+c}\,\frac{v_n(\gamma)}{P_n},
\]
where the values on the right refer to the original laws and we
used $P_n\le n$. Taking limits gives $C_n(\beta)<C_n(\gamma)$.

\emph{The two-point bound.}
We now hold the probabilities in $\mathcal K_n$ fixed as $\beta$
varies. The offer values may change. By \eqref{eq:increment-excess} and
induction, each $\Delta_j$ is a polynomial in $\epsilon$ with
nonnegative coefficients. Thus the increments and their sum $v_n$
are nonincreasing in $\beta$. For $\beta>0$ separate the first
interval in \eqref{eq:program} to obtain
\[
 S(\beta):=\frac{\overline P_n-Dv_n}{\beta}
  =nf_0-f_0^n-\sum_{j=1}^{n-2}
        \left(\frac D\beta+\varphi(f_j)\right)\Delta_j
        -\frac D\beta\Delta_{n-1}.
\]
As $D/\beta=n/\beta-(n-1)$, $S$ is nondecreasing. The zero vector
gives $S=0$, so
\[
 \frac{u_n(\beta)}{C_n(\beta)}-1
 =\frac{\beta}{D}\max_{\mathcal K_n}\frac{(S(\beta))_+}{v_n}.
\]
The maximum is nondecreasing. Since $\beta/D$ is strictly increasing,
the right side increases strictly once positive.

By Corollary~\ref{cor:finite} we have $C_n=u_n$ for all sufficiently
small $\beta$, including zero. The minimum in
Theorem~\ref{th:finiteopt} is continuous for $\beta>0$ by compactness.
Since $1<K_n<n$, we have $0<\beta_n^\circ<1$. Here $K_n\le2$
by \eqref{eq:capacity} and $K_2<2$ by Proposition~\ref{prop:two}.
At $\beta_n^\circ$ we have $C_n<\alpha_n=u_n$. Thus equality with
$u_n$ holds on a closed interval $[0,\widehat\beta_n]$ with
$0<\widehat\beta_n<\beta_n^\circ$. The error $E_n$ is zero there,
increases strictly from $\widehat\beta_n$ to $\beta_n^\circ$ and
decreases strictly thereafter by the strict increase of $C_n$.
This proves the identity in \eqref{eq:envelope} and uniqueness.
\end{proof}

\subsection{The cost of departing from the classical probabilities}\label{app:rate}

At the classical probabilities $f_j=y_j$ with $s_{j+1}=f_j$,
equality in \eqref{eq:adjacent} gives
\[
 \overline P_n-Kv_n
  =\epsilon\sum_{j=0}^{n-2}v_{j+1}G_{j+1}(y_j)>0
 \qquad(0<\beta<1),
\]
since $G_{j+1}$ vanishes only at $y_{j+1}>y_j$. How much can we
gain by changing these probabilities? The two terms in
\eqref{eq:adjacent} are weighted by $v_{j+1}$ and its last increment
$\Delta_j$. When the ratio is below the two-point guarantee, the
increment cannot be too small relative to the value.

\begin{lemma}\label{lem:relative-increments}
Suppose $D\ge K$ and $\overline P_n>Dv_n$. For all sufficiently large $n$, every $\Delta_j$ is positive and
\begin{equation}\label{eq:q-estimate}
 q_j:=\frac{\epsilon v_{j+1}}{\beta\Delta_j}
 =O\big((j+1)/n\big)\qquad(0\le j\le n-2),
\end{equation}
uniformly over such $\beta$ and points of the program.
\end{lemma}
\begin{proof}
By \eqref{eq:first-interval}, $K\le D<\beta nK/(n-1)$. Thus $\epsilon\asymp 1/n$ and $\beta\to1$. Fix $1\le i\le n-1$. Expanding the first $i$ intervals of \eqref{eq:program} and using \eqref{eq:finite-rec} gives
\[
 \overline P_n
 = Dv_i+n\Delta_i-n\epsilon v_i s_i
 -\beta\sum_{j<i}\Delta_j f_j^n
 -\beta\sum_{j=i}^{n-2}\Delta_j\varphi(f_j).
\]
On the remaining intervals \eqref{eq:classical-backward} and $\Delta_{j+1}\ge f_j\Delta_j$ yield
\[
 K(v_n-v_i)+\sum_{j=i}^{n-2}\Delta_j\varphi(f_j)\ge b_i\Delta_i.
\]
Using $D\ge\beta K$ and $\overline P_n>Dv_n$, we obtain
\begin{equation}\label{eq:cut-estimate}
 \epsilon v_i s_i < a_i\Delta_i,\qquad
 a_i=1-\beta b_i/n=\epsilon+\beta z_{i-1}.
\end{equation}
In particular $\Delta_i>0$. By \eqref{eq:increment-excess},
$\Delta_i\le s_i(\beta\Delta_{i-1}+\epsilon v_i)$, so $s_i>0$ and
\[
 q_{i-1}<\frac{a_i}{1-a_i}.
\]
For $i\le h+1$, where $h=\lfloor\sqrt n\rfloor$, this is $O(i/n)$ by \eqref{eq:classical-spacing}.

We claim that $s_h>1/2$ for large $n$. Otherwise $s_i\le1/2$ through $i=h$. Iterating the upper bound on $\Delta_i$ then gives $\Delta_h\le2^{-h}+\epsilon v_h$. Since $v_h\ge1$ and $\epsilon\asymp1/n$, this would imply $q_h\ge1-o(1)$, contradicting $q_h=O((h+1)/n)$. For $h\le i\le n-2$ we now have $s_i>1/2$, so \eqref{eq:cut-estimate} gives
\[
 q_i=\frac{\epsilon}{\beta}\left(1+\frac{v_i}{\Delta_i}\right)
 \le\frac{\epsilon+2a_i}{\beta}=O((i+1)/n).
\]
\end{proof}

At a point satisfying the hypotheses of Lemma~\ref{lem:relative-increments},
divide the $j$th summand in \eqref{eq:adjacent} by $\beta\Delta_j$.
The result is $T_j(q_j,f_j)$, where
\[
 T_j(q,f)=q[G_{j+1}(f)-G_j(f)]-G_j(f),\qquad
 T_j^*(q)=\max_{0\le f\le1}T_j(q,f).
\]
Fix $j$ and abbreviate $z=z_j$, $\lambda=\lambda_j$. For any
$0\le q=O(z)$, we have $q\lambda/z=O(1/n)$. Thus $z-q\lambda\ge z/2$
for large $n$. The terms depending on $f$ are $n(z-q\lambda)f-f^n$,
whose maximum is attained at $(z-q\lambda)^{1/(n-1)}$. It follows that
\begin{equation}\label{eq:curvature}
 T_j^*(q)=H(z-q\lambda)-(1+q)H(z)+qH(z+\lambda).
\end{equation}
The linear terms in the Taylor expansions about $z$ cancel. On
$[z/2,1]$ we have $H''(t)=\frac{n}{n-1}t^{-(n-2)/(n-1)}\le4/z$, so
\begin{equation}\label{eq:curvature-bound}
 0\le T_j^*(q)\le 2q(1+q)\lambda^2/z=O(n^{-2}).
\end{equation}
In particular the sum in \eqref{eq:adjacent} is at most
$O(n^{-2})v_n$. To get the constant we have to see how much the
probabilities can change without losing this improvement.

\subsection{The distance between the two cutoffs}\label{app:coefficient}

We determine the leading term in the error at $\beta_n^\circ$. This will also give the distance from $\beta_n^\circ$ to the last value of $\beta$ for which two offer values suffice.

The crossover $\theta_*=\alpha_*^{-1}-1$ in Figure~\ref{fig:curve}
solves the classical equation \cite{Kertz86,CFHOV21}
\begin{equation}\label{eq:kertz}
 \int_0^1\frac{dy}{\theta_*+y(1-\log y)}=1 .
\end{equation}
For $0\le z\le1$ let
\[
 w(z)=\theta_*+z(1-\log z),\qquad
 V(z)=\theta_*\int_0^z\frac{du}{w(u)^2},\qquad
 Q(z)=w(z)V(z),
\]
with $w(0)=\theta_*$. The constant in Theorem~\ref{th:stopping} is
\begin{equation}\label{eq:leading-constant}
 \kappa=\frac{\theta_*}{2V(1)}
       \int_0^1\frac{Q(z)(1+Q(z))}{z}\,dz .
\end{equation}
Here $Q(z)/z\to1$ as $z\downarrow0$.

\begin{lemma}\label{lem:leading}
For any sequence of program points with $D\ge K$ and $\overline P_n>Dv_n$,
\begin{equation}\label{eq:leading-upper}
 \limsup_{n\to\infty} n^2\left(\frac{\overline P_n}{v_n}-K\right)\le\kappa .
\end{equation}
Conversely, whenever $n(1-\beta)\to\theta_*$, one can choose program points for which the expression on the left converges to $\kappa$.
\end{lemma}
\begin{proof}
Put $z_{-1}=0$. The classical recursion gives, uniformly in $0\le j\le n-1$,
\begin{equation}\label{eq:mesh}
 n(z_j-z_{j-1})=K-1+nz_j-H(z_j)=w(z_j)+o(1).
\end{equation}
Indeed, expanding $z^{1/(n-1)}$ about exponent zero gives an error in $nz-H(z)$ bounded by $z(\log z)^2/[2(n-1)]$. Denote the classical increments by $\Delta_j^0=\prod_{i<j}y_i$. Then, uniformly in $j$,
\begin{equation}\label{eq:classical-limits}
 \Delta_j^0=\frac{\theta_*}{w(z_j)}+o(1),\qquad
 \frac1n\sum_{i=0}^j\Delta_i^0=V(z_j)+o(1).
\end{equation}
For the first equality take logarithms. By \eqref{eq:mesh} the sum of $(\log z_i)/(n-1)$ over $i<j$ differs by $o(1)$ from
\[
 \int_0^{z_j}\frac{\log u}{w(u)}\,du
   =\log\frac{\theta_*}{w(z_j)}.
\]
The contribution from $z_i\le a$ is $O(a(1+|\log a|))$ by \eqref{eq:classical-spacing}, so the logarithm at zero causes no difficulty. A second Riemann sum gives the other equality.

\emph{The increments of a competing law.}
Suppose $D\ge K$ and $\overline P_n>Dv_n$. By \eqref{eq:first-interval}, $n\epsilon\to\theta_*$. We first show that the two limits in \eqref{eq:classical-limits} are unchanged if we replace $\Delta_j^0$ by $\Delta_j$.

By \eqref{eq:adjacent}, $\beta\sum_{j=0}^{n-2}\Delta_j T_j(q_j,f_j)
\ge\overline P_n-Kv_n$. Since $q_j=O(z_j)$,
\eqref{eq:curvature-bound} applies also to $2q_j$. Using
$2T_j(q_j,f_j)=T_j(2q_j,f_j)-G_j(f_j)$ and $\overline P_n>Kv_n$ yields
\[
 \sum_{j=0}^{n-2}\Delta_jG_j(f_j)=O(v_n/n^2)=O(1/n),
\]
since $v_n\le n$ by Theorem~\ref{th:finiteopt}. From \eqref{eq:classical-slack} and $\Delta_{j+1}\ge f_j\Delta_j$,
\[
 \Delta_{j+1}\ge (1-1/n)y_j\Delta_j-\frac{\Delta_j G_j(f_j)}{nz_j}.
\]
The sum of the subtracted terms is $O(1/n)$ because $nz_j$ is bounded away from zero. The product of the multipliers is bounded away from zero by \eqref{eq:classical-limits}. Thus $\inf_j\Delta_j$ is bounded away from zero and $\sum_jG_j(f_j)=O(1/n)$.

To see what this implies for the probabilities, set $u_j=n(f_j/y_j-1)$. Then
\[
 \frac{G_j(f_j)}{z_jy_j}=(1+u_j/n)^n-1-u_j .
\]
The left side is uniformly bounded. For $u_j\ge0$ the right side is at least $u_j^2/4$, and for $u_j<0$ it is at least $-1-u_j$. Hence the $u_j$ are bounded. On a bounded interval Taylor's formula gives a lower bound of a positive constant times $u_j^2$ for all large $n$. Cauchy--Schwarz now gives
\[
 \sum_{j=0}^{n-2}|f_j-y_j|
 \le\frac{C}{n}
 \left(\sum_j G_j(f_j)\right)^{1/2}
 \left(\sum_j z_j^{-1}\right)^{1/2}
 =O(\sqrt{\log n}/n).
\]
By interlacing in \eqref{eq:increment-excess},
$\sum_j e_{j+1}\le\epsilon v_n(1-f_0)=o(1)$.
Subtract the classical recursion from \eqref{eq:increment-excess}.
Since $\Delta_i^0\le1$ and $f_i\le1$,
\[
 \max_j|\Delta_j-\Delta_j^0|
 \le\sum_{i=0}^{n-2}\big(|f_i-y_i|+e_{i+1}\big)=o(1).
\]
In particular
\begin{equation}\label{eq:q-limit}
 v_{j+1}/n=V(z_j)+o(1),\qquad q_j=Q(z_j)+o(1)
\end{equation}
uniformly in $j$ (with $q_j$ defined through $n-2$).

\emph{The upper bound.}
For each fixed $a>0$, Taylor expansion in \eqref{eq:curvature} gives uniformly over $z_j\ge a$,
\begin{equation}\label{eq:curvature-limit}
 n^2T_j^*(q_j)=\frac{w(z_j)^2}{2z_j}Q(z_j)(1+Q(z_j))+o(1).
\end{equation}
Indeed, $n\lambda_j=w(z_j)+o(1)$ and $H''(z)\to1/z$ uniformly away from zero. Over the whole range $n^2T_j^*(q_j)$ is bounded by \eqref{eq:curvature-bound}. The indices with $z_j<a$ therefore contribute $O(a)$ to the weighted sum below. Applying \eqref{eq:mesh}, \eqref{eq:classical-limits} and \eqref{eq:q-limit} and letting $a\downarrow0$, we obtain
\[
 \frac{\beta}{v_n}\sum_{j=0}^{n-2}\Delta_j n^2 T_j^*(q_j)
 \longrightarrow
 \frac1{V(1)}\int_0^1 \frac{\theta_*}{w(z)}
       \frac{w(z)^2}{2z}Q(z)(1+Q(z))\,\frac{dz}{w(z)}
 =\kappa .
\]
This proves \eqref{eq:leading-upper}.

\emph{A law attaining the bound in the limit.}
Now suppose only that $n\epsilon\to\theta_*$. The maximizing $f$ in \eqref{eq:curvature} depends on $q_j$, which in turn depends on the earlier choices. Instead use the limiting values $Q_j=Q(z_j)$ and put
\[
 f_j=(z_j-Q_j\lambda_j)^{1/(n-1)},\qquad s_{j+1}=f_j.
\]
These choices are admissible for large $n$. In fact $Q_j=O(z_j)$, so the bases of the powers are positive. Also $nQ_j\lambda_j=Q(z_j)w(z_j)+o(1)$ uniformly, so consecutive corrections $Q_j\lambda_j$ differ by $o(1/n)$, whereas the spacings of the $z_j$ are bounded below by a positive constant times $1/n$.

Since $Q_j\lambda_j/z_j=O(1/n)$, we have $|f_j-y_j|=O(n^{-2})$ uniformly. As before $\sum_j e_{j+1}=o(1)$, giving \eqref{eq:q-limit} and $q_j=O(z_j)$. By construction $T_j(Q_j,f_j)=T_j^*(Q_j)$. Replacing $Q_j$ by $q_j$ in $T_j$ changes its value by
\[
 (q_j-Q_j)\big[H(z_j+\lambda_j)-H(z_j)
                 -\lambda_j H'(z_j-Q_j\lambda_j)\big].
\]
The bracket is $O(\lambda_j^2/z_j)$ by the bound on $H''$. After multiplication by $n^2$, the change is uniformly bounded and tends to zero uniformly on $z_j\ge a$ for each $a>0$. Thus the preceding Riemann sum has the same limit for $T_j(q_j,f_j)$. Since equality holds in \eqref{eq:adjacent} for our choice of the $s_i$, the result follows.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:stopping}]
At $\beta_n^\circ$ we have $D=K$ and $1/C_n(\beta_n^\circ)>K$. Applying the two parts of Lemma~\ref{lem:leading} gives $n^2(1/C_n(\beta_n^\circ)-K)\to\kappa$. Now fix $s>0$ and take $\beta=\beta_n^\circ-s/n^3$. Then $n^2(D-K)\to s$. If $s<\kappa$, the construction gives $\overline P_n>Dv_n$ for large $n$. If $s>\kappa$, the upper bound rules out this inequality for all sufficiently large $n$. The cutoff assertion gives $n^3(\beta_n^\circ-\widehat\beta_n)\to\kappa$.

Finally,
\[
 n^2 E_n(\beta_n^\circ)=
 C_n(\beta_n^\circ)\,n^2\bigl(1/C_n(\beta_n^\circ)-K_n\bigr)
 \longrightarrow\alpha_*\kappa .
\]
This gives the asymptotic in \eqref{eq:envelope}.
\end{proof}

Since $C_n$ increases and equals $u_n$ up to $\widehat\beta_n$, we
also have, uniformly in $\beta$,
\begin{equation}\label{eq:finite-window}
 \frac1{C_n(\beta)}
 \le\max\left\{D,\frac1{u_n(\widehat\beta_n)}\right\}
 =\max\left\{D,K_n+\frac{\kappa+o(1)}{n^2}\right\}.
\end{equation}

\section{Fully naive selection}\label{app:naive}

\subsection{The value of commitment}\label{app:naive-commit}

Write $W_j=\sum_{i=1}^j w_i$, with $W_0=0$.
Subscripts $n,r$ on welfare indicate $n$ offers and $r$ interchangeable slots.
A lone subscript denotes a single slot.

\begin{theorem}\label{th:naive}
For i.i.d.\ offers and $n\ge2$, the fully naive single-sale online guarantee is
\[
 A_{U_{1,n}}^N(\beta,\delta)=\frac{1+\beta\delta W_{n-2}}{W_n-\beta\delta^{n-1}} .
\]
It equals one at $n=1$, and reduces to $\beta+(1-\beta)^2/(n-\beta)$ at $\delta=1$.
For fixed $\delta<1$ it tends to $1-\delta+\beta\delta$ as $n\to\infty$.
\end{theorem}
\begin{proof}
Fix a law, put $m=n-1$, $v=O_m^\delta$, $t=\beta\delta v$, and $z=N_n^{\beta,\delta}$.
The naive first self uses threshold $t$ and the actual reward from declining is $\delta N_m^{\beta,\delta}\ge t$ by Lemma~\ref{lem:bounds}.
Hence $z\ge\E\max\{X,t\}\ge\mu$.
For every $j\ge2$,
\[
 O_j^\delta=\E\max\{X,\delta O_{j-1}^\delta\}
 \le z+\pos{\delta O_{j-1}^\delta-t}.
\]
We have $\delta z\ge t$.
Otherwise the displayed bound, starting from $O_1^\delta=\mu\le z$, would give $O_j^\delta\le z$ through $j=m$, contradicting $t=\beta\delta O_m^\delta>\delta z$.
Set $u_1=z$ and $u_j=z+\delta u_{j-1}-t$.
Then $u_j\ge z$ and induction gives $O_j^\delta\le u_j$.
Solving the recursion yields
\[
 v\le W_m z-W_{m-1}t,\qquad
 v\le \frac{W_m z}{1+\beta\delta W_{m-1}} .
\]
Since $t\le\delta v$ and $L(t)=\E\pos{X-t}\le z-t$,
\[
 O_n^\delta=\delta v+L(\delta v)
 \le z+(1-\beta)\delta v
 \le z\left(1+\frac{(1-\beta)\delta W_m}{1+\beta\delta W_{m-1}}\right).
\]
The desired denominator follows from $1+\beta\delta W_{m-1}+(1-\beta)\delta W_m=W_n-\beta\delta^m$.

For sharpness let $\beta<1$ and choose
\[
 a_*=\frac{\beta\delta W_m}{1+\beta\delta W_{m-1}}<a<\delta .
\]
Use the mean-one law \eqref{eq:two}.
The rational seller accepts a high offer and declines a low one before the last date, since $O_j^\delta\ge1$ and $a<\delta$.
Thus $O_1^\delta=1$ and $O_j^\delta=(1-a)+\delta O_{j-1}^\delta+q(a-\delta O_{j-1}^\delta)$.
The last term is nonpositive, so $O_j^\delta\le W_j-aW_{j-1}$, with convergence to equality at each fixed $j$ as $H\to\infty$.
The first naive threshold is at most $\beta\delta(W_m-aW_{m-1})<a$.
Thus $N_n^{\beta,\delta}=1$.
Taking $H\to\infty$ and then $a\downarrow a_*$ gives $1/(W_n-a_*W_m)$, the stated ratio since $W_nW_{n-2}-W_{n-1}^2=-\delta^{n-2}$.
At $\beta=1$ the seller implements the optimal rule.
\end{proof}

For several sales with $\delta=1$, both naive ratios tend to $\beta$ if $r\to\infty$ and $n/r\to\infty$ at fixed $\beta$.
Indeed, $N\ge\beta O$ and Corollary~\ref{cor:capacity} at $\beta=1$ give the lower bounds.
To approach the lower bounds when $\beta<1$, let the offer equal $1$ with probability $q=\sqrt{r/n}$ and $\beta$ otherwise.
The rational marginal value of an extra slot is at most one (simulate the policy with that slot and forgo its last acceptance if necessary).
Thus the naive seller accepts every feasible offer, getting $r[\beta+(1-\beta)q]$.
By Lemma~\ref{lem:twoval}, $O=P=r\beta+(1-\beta)\E\min\{r,\Bin(n,q)\}$.
The binomial mean is much larger than $r$, so $O/r\to1$.
The endpoint $\beta=1$ follows directly from Corollary~\ref{cor:capacity}.

\paragraph{Three i.i.d.\ offers.}
On $U_{2,3}$, a small increase in $\beta$ can change the sophisticated seller's first decision from rejection to acceptance. Let the common law have mean one and lowest value $a\in(0,1)$ of probability $p\in(0,1)$. With two offers left, two slots have continuation value $2$. With one slot, declining the penultimate offer only when it equals $a$ gives $V=1+p(1-a)$, since the last draw has mean one. The continuation difference at the first decision is $d=2-V$, with $a<d<1$. For these continuations, the cutoff $\beta d$ equals $a$ at $\beta=a/d$.

Put a small mass $q>0$ at an intermediate value $b$ just above $a/d$, and put the remaining mass at the high value that preserves the mean. Choose $q<\min\{1-p,p(d-a)\}$. At $b=a/d$ we have $b[d-q(1-b)]<a=bd$, so by continuity we may choose $a/d<b<1$ with
\[
 b[d-q(1-b)]<a<bd.
\]
Just below $\beta=b$, the inequalities put a first offer of $a$ between the two sellers' cutoffs. The sophisticated seller waits and the naive seller accepts. Both accept either higher offer, so waiting on $a$ gives the sophisticated seller an expected advantage of $p(d-a)$. Just above $b$, a seller with one slot and two offers left declines both $a$ and $b$. His continuation value rises from $V$ to $V+q(1-b)$, the committed value anticipated by the naive seller. The sophisticated first self now accepts every offer. The one-slot gain $q(1-b)$ is smaller than the $p(d-a)$ he loses on the first decision, so his welfare falls.

\subsection{The prophet ratio for one sale}\label{app:naive-prophet}

Fix $0<\beta<1$ and $\delta=1$. We write $o_j$ and $N_j$ for the committed and the naive seller's expected rewards with $j$ offers to come, with $o_0=N_0=0$. Recall that the naive seller takes the current offer if it is at least $\beta o_{j-1}$. In particular, when he declines an offer his expected reward $N_{j-1}$ is at least as large as his cutoff, by Lemma~\ref{lem:bounds}.

\begin{lemma}\label{lem:naive-limit}
The limit of $C_n^N(\beta)$ exists.
\end{lemma}
\begin{proof}
Suppose we want to use an example with $n$ offers for a longer horizon $m$. At each of the $m$ dates, with probability $p$ draw an offer from the original law $F$ and otherwise give the seller zero, independently across dates. Call the former dates active and denote the new law by $G$. A difficulty with taking $p=n/m$ is that the seller may get several active dates in quick succession. He will then expect more offers than he would have at the corresponding stage of the original problem, and may decline an offer he would have taken there.

Put $h=n^{2/3}$ and $p=(n-h)/m$. Write $J_i$ for the number of active dates up to and including $i$ and $J=J_m$. By Kolmogorov's maximal inequality, the event
\[
  \mathcal A=\{J_i-pi\le h\text{ for }1\le i\le m\}
  \quad\text{satisfies}\quad
  \Prob(\mathcal A^c)\le n/h^2 .
\]
On $\mathcal A$, at the $j$th active date $i$ we have $p(m-i)\le n-j$.

The committed value $o_k(F)$ is concave in $k$, since $o_{k+1}-o_k=L_X(o_k)$ is nonincreasing for $X\sim F$. Giving the committed seller the future active dates in advance can only help him. Thus, for $B\sim\Bin(m-i,p)$, at the dates just described,
\[
 o_{m-i}(G)\le \E o_B(F)\le o_{n-j}(F),
\]
where the second inequality uses linear interpolation. Thus at date
$i$ the naive seller uses a cutoff no higher than the one he would
use at date $j$ in the original problem. He computes it without
knowing which future dates will be active.

Fix an activation schedule in $\mathcal A$. If the seller on $G$ takes an active offer that the seller on $F$ declines, the latter earns in expectation at least his cutoff, hence more than the offer. If both decline we can compare the next active offers. Since $J\le n$, backward induction gives a conditional expected reward of at most $N_n(F)$ for the seller on $G$. A sale at an inactive date pays zero.

On any schedule the conditional expected reward is at most $P_J(F)$. Keeping a uniformly chosen subset of the draws gives
\[
 \min\{1,J/n\}P_n(F)\le P_J(F)\le\max\{1,J/n\}P_n(F).
\]
Since $\E|J-n|\le h+\sqrt n$, the contribution from $\mathcal A^c$ is $o(P_n(F))$ and $P_m(G)=\E P_J(F)\ge(1-o(1))P_n(F)$. The errors are uniform in $m\ge n$ and $F$. Taking infima gives $C_m^N(\beta)\le C_n^N(\beta)+o(1)$. Now take the limit superior in $m$ and the limit inferior in $n$.
\end{proof}

We next choose laws approaching the classical ratio. We need the
increase in the committed value from one more offer to be of the
same order at every horizon from one to $n$.

\begin{lemma}\label{lem:classical-law}
There are absolute constants $M,\gamma>0$ and laws of $Y=Y_n$ such that
\begin{equation}\label{eq:classical-law}
 o_n(Y)=1,\qquad P_n(Y)\longrightarrow K_*:=1/\alpha_*,
 \qquad
 \frac{\gamma}{n}\le o_{i+1}(Y)-o_i(Y)\le\frac{M}{n}
 \quad(0\le i<n).
\end{equation}
For each $0<a<b<1$ there is a $c_{a,b}>0$ such that $\Prob(a<Y<b)\ge c_{a,b}/n$ for all sufficiently large $n$.
\end{lemma}
\begin{proof}
Use the classical minimizers $f_i=y_i$ in Appendix~\ref{app:classical}.
At mean one, the successive increments are the products $\Delta_i^0$
in \eqref{eq:classical-limits}. They lie between a positive absolute
constant and one. The construction in Theorem~\ref{th:finiteopt} at
$\beta=1$ places mass $y_i-y_{i-1}$ at the $i$-offer stopping value
for $1\le i\le n-2$. Choosing the last support point sufficiently
large makes the prophet-to-stopping ratio at least $K_n-1/n$ without
changing the stopping values. Scaling the $n$-offer stopping value
to one gives \eqref{eq:classical-law}.

For large $n$ at least $(b-a)n/(2M)$ of these stopping values lie
in $(a,b)$. By the mean value theorem each has mass at least
$(z_i-z_{i-1})/(n-1)$, which is bounded below by a positive constant
times $n^{-2}$ by \eqref{eq:classical-spacing}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:naive-prophet}]
Write $C_*^N(\beta)$ for the limit in Lemma~\ref{lem:naive-limit}.

\emph{The lower bound.}
Suppose that $C_*^N(\beta)=\beta\alpha_*$. Choose laws approaching this value and normalize $o_n=1$. Since $N_n\ge\beta$ and $P_n\le1/\alpha_n$, we must have $N_n\to\beta$ and $P_n\to K_*$.

Put $D_j=N_j-\beta o_j$. Conditioning on the first offer gives
\begin{align*}
 D_{j+1}
 &=\Prob(X<\beta o_j)D_j+L_X(\beta o_j)-\beta L_X(o_j)\\
 &\ge\Prob(X<\beta o_j)D_j+(1-\beta)(o_{j+1}-o_j).
\end{align*}
Let $i$ be the first index with $o_i\ge1/2$, and put $a=\beta/2$, $p=\Prob(X\ge a)$. From $i$ onwards the coefficient of $D_j$ is at least $1-p$. Keeping the increment that first takes the value to $1/2$ or above gives
\[
 D_n\ge(1-\beta)(1-p)^{n-i}(o_n-o_{i-1})
 \ge \tfrac12(1-\beta)(1-p)^n.
\]
As $D_n\to0$, we must have $np\to\infty$. But $o_n/P_n\to\alpha_*$
and $P_n\to K_*$, contradicting Lemma~\ref{lem:rare} for $r=1$.

\emph{The classical upper bound.}
Use the laws of Lemma~\ref{lem:classical-law} and take $\beta<a<b<d<1$. At each date with committed continuation $o_j\ge d$, the naive seller takes any offer in $(a,b)$ and thereby gives up at least $d-b$ in expected reward relative to continuing optimally. For large $n$ there are at least $(1-d)n/(2M)$ such dates by \eqref{eq:classical-law}. Each is reached with probability at least $(1-M/(n\beta d))^n$ for large $n$, since every earlier cutoff is at least $\beta d$ and $\E Y\le M/n$.
Indeed, the one-step losses add with just these probabilities, by the recursion
\[
 o_{j+1}-N_{j+1}
 =\ell_\beta(o_j)+\Prob(Y<\beta o_j)(o_j-N_j).
\]
Lemma~\ref{lem:classical-law} now gives $\liminf_n(o_n-N_n)>0$. As $P_n\to K_*$, this proves $C_*^N(\beta)<\alpha_*$.

\emph{Taking the first offer.}
Put $b_0=\beta/(1-\beta)$. If the naive seller takes the first offer almost surely, write $X=b+Y$ with $b=\operatorname{ess\,inf}X$. Adding $b$ increases both the committed and the prophet values by $b$ at every positive horizon. Thus for $n\ge2$,
\[
 b\ge\beta(b+o_{n-1}(Y)),\qquad
 b\ge b_0(1-1/n)o_n(Y),
\]
where we used concavity in the horizon. Since $N_n(X)=b+\E Y$ and $P_n(X)\le b+K_n o_n(Y)$, the limiting lower bound for these laws is $b_0/(b_0+K_*)$. Equality in the limit follows by adding $b_0$ to the offers in Lemma~\ref{lem:classical-law}.

\emph{Allowing the seller to wait.}
We can lower the payment $b_0$ if the seller has to wait for it.
Let $Y$ have the law of Lemma~\ref{lem:classical-law}. Fix a large
integer $k$ and let $n>k$. At each date retain the draw if it falls
in the upper $k/n$ fraction of the law, splitting an atom at the
quantile independently if necessary. Pay $b+Y$ on retained draws
and zero otherwise. Put
\[
 \ell=\left\lfloor\frac{n\log k}{2k}\right\rfloor,\qquad
 b=b_0\left(1-\frac{\gamma\log k}{3k}\right).
\]
Call the new offer $X$. With $\ell$ dates the seller may never see a positive offer. Even if he could collect the $Y$ component of every draw, his expected reward would satisfy
\[
 o_\ell(X)\le b[1-(1-k/n)^\ell]+\ell M/n<b
\]
for $k$ sufficiently large and then $n$ sufficiently large. Indeed, $(1-k/n)^\ell\to k^{-1/2}$, whereas $\ell M/n\le M\log k/(2k)$.

Since $X\le b+Y$, starting the committed recursion at $o_\ell(X)\le b$ and iterating $n-\ell$ times gives
\[
 o_n(X)\le b+o_{n-\ell}(Y)
 \le b+1-\gamma\ell/n\le b+1-\frac{\gamma\log k}{3k}
 =b/\beta .
\]
The naive seller therefore takes the first positive offer. Its conditional mean is at most $b+M/k$. Every discarded value of $Y$ is at most $M/k$ since $\E Y\le M/n$. If any draw is retained, a largest $Y$ is retained. Hence
\[
 \limsup_{n\to\infty}\frac{N_n(X)}{P_n(X)}
 \le \frac{b+M/k}{b(1-e^{-k})+K_*-M/k}
 <\frac{b_0}{b_0+K_*}
\]
for all sufficiently large fixed $k$. The last inequality follows by cross multiplication, since $K_*(b_0-b)$ is of order $(\log k)/k$ and the remaining terms are $O_\beta(1/k)$. This proves the second strict upper bound.
\end{proof}
\paragraph{An example with three offer values.}
Take $\beta=0.79$, $a=1.7$ and $\lambda=3.5$. For $n\ge4$ let each offer pay $a$ with probability $\lambda/n$, $n^2$ with probability $1/n^3$ and zero otherwise. The committed recursion is
\[
 o_{j+1}-o_j=\frac{1+\lambda(a-o_j)_+}{n}-\frac{o_j}{n^3},
 \qquad o_0=0.
\]
Until $o_j$ reaches $a$, it equals
\[
 \frac{1+\lambda a}{\lambda+n^{-2}}
   \left[1-\left(1-\frac{\lambda}{n}-\frac1{n^3}\right)^j\right].
\]
The first such crossing thus occurs after a fraction $\log(1+\lambda a)/\lambda$ of the horizon in the limit. Thereafter the increments are $1/n+O(n^{-3})$, since $o_j\le n\E X=1+\lambda a$. Hence
\[
 \beta o_n\longrightarrow
 \beta\left(a+1-\frac{\log(1+\lambda a)}{\lambda}\right)
 =1.69539\ldots<a .
\]
For large $n$ the naive seller takes the first positive offer. Its conditional mean tends to $a+1/\lambda$, and the probability of seeing one tends to $1-e^{-\lambda}$. The prophet gets $n^2$ with probability $1-(1-n^{-3})^n$ and otherwise takes $a$ if it occurs. Thus
\[
 \frac{N_{n,1}}{P_n}\longrightarrow
 \frac{(a+1/\lambda)(1-e^{-\lambda})}{1+a(1-e^{-\lambda})}
 =0.72706\ldots ,
\]
whereas taking the first offer for sure gives a limiting guarantee of $0.73713\ldots$.

\section{Holding the offer law fixed}\label{app:fixed}

The infimum defining $C_{n,r}(\beta)$ allows the offer distribution to vary with $n$. Here all offers are independent draws from a single distribution $F$ at every horizon, and $\delta=1$. Under these assumptions, deleting loops leaves $R$, $N$, $O$ and $P$ unchanged.

For one unit and a fixed offer law $F$, the commitment loss satisfies
\[
 \frac{o_n-v_n}{P_n}\longrightarrow 0
\]
whenever $n(1-\beta_n)$ remains bounded. Theorem~\ref{th:commit} gives $o_n-v_n\le(n-1)(1-\beta_n)\mu$. If $F$ is unbounded, $P_n\to\infty$. If $F$ has finite essential supremum $s$, then $o_k\uparrow s$ because the seller can wait for an offer arbitrarily near $s$. For fixed $k$ and $n\ge k$, horizon monotonicity and the same theorem give $v_n\ge o_k-(k-1)(1-\beta_n)\mu$. Letting $n$ tend to infinity and then $k$ gives $v_n\to s$, and $P_n\to s$ as well. Thus laws that approach the part of \eqref{eq:multi-curve} below $\alpha_*$ must vary with $n$.

\subsection{Bounded offers}

\begin{corollary}[Fixed bounded offers]\label{cor:fixed-bounded-law}
Let $X\ge0$ have bounded support and positive mean. Write $R_M^\beta(X)$ for sophisticated welfare on an ordered matroid $M$. Then
\[
 \lim_{\beta\uparrow1}\ \inf_M \frac{R_M^\beta(X)}{O_M(X)}=1,
\]
where the infimum ranges over all finite ordered matroids of positive rank.
\end{corollary}
\begin{proof}
Let $s$ be the essential supremum of $X$ and fix $0<t<s$. Capping at $t$ removes mean $c=\E(X-t)_+>0$. At a continuation $0\le d\le t$, premature acceptance loses at most $(1-\beta)d$. Once $(1-\beta)t\le c$, Corollary~\ref{cor:cap} applies to every $M$. Since $X\wedge t\ge(t/s)X$ almost surely, monotonicity and scaling of the committed recursion give
\[
 R_M^\beta(X)\ge O_M(X\wedge t)\ge (t/s) O_M(X).
\]
For each $t<s$ this lower bound holds on every $M$ once $\beta$ is close enough to one. Let $t\uparrow s$ and use $R_M^\beta(X)\le O_M(X)$.
\end{proof}

Fix the offer law and vary the matroid. By \eqref{eq:bounds}, the fully naive seller earns at least a fraction $\beta$ of the committed reward on every matroid. Under the conditions below, the sophisticated seller's ratio with one slot tends to the infimum over matroids as the horizon grows.

\begin{proposition}[A sharp bound for bounded offers]\label{prop:bounded-ratio}
Suppose the offer law is continuous with finite upper endpoint $s>0$. Let $t_\beta$ be the least nonnegative solution of $h_\beta(t)=t$. If $\ell_\beta$ is nondecreasing on $[0,t_\beta]$, then
\[
 \inf_M \frac{R_M^\beta(X)}{O_M(X)}=\frac{t_\beta}{s}.
\]
One unit approaches equality as the horizon grows. The hypothesis holds for a nondecreasing density on $[0,s]$. In particular, for uniform offers on $[0,s]$ the sharp ratio is $1/(2-\beta)$.
\end{proposition}
\begin{proof}
With one unit the seller iterates $v_{k+1}=h_\beta(v_k)$ from $v_0=0$. The map is continuous for an atomless law and is nondecreasing, with $h_\beta(0)>0$ and $h_\beta(s)\le s$. Thus the iterates increase to its first fixed point $t_\beta$. The committed value tends to $s$ by waiting for an offer arbitrarily near the upper endpoint.

At $t=t_\beta$ the fixed-point equation gives $\ell_\beta(t)=\Phi_X(t)-t=\E(X-t)_+$. Monotonicity of $\ell_\beta$ now makes capping at $t$ valid on every matroid. Since $X\wedge t\ge(t/s)X$, Corollary~\ref{cor:cap} gives the matching lower bound. For a nondecreasing density $f$, the expression
\[
 \ell_\beta(d)=d^2\int_\beta^1(1-u)f(d\,u)\,du
\]
is nondecreasing for $0\le d\le s$. For the uniform law, $\ell_\beta(t)=(1-\beta)^2t^2/(2s)$ and $\E(X-t)_+=(s-t)^2/(2s)$. Their first intersection is $t=s/(2-\beta)$.
\end{proof}

\subsection{Unbounded offers and mean residual life}\label{sec:residual-life}

For an unbounded offer law, the mean residual life $m(y)=\E[X-y\mid X\ge y]$ is the conditional mean excess, so $L_X(y)=\Prob(X\ge y)m(y)$. If accepting costs $d\ge0$ in continuation reward, the cutoff is $\beta d$. Conditional on acceptance the expected offer is $\beta d+m(\beta d)$, so the sale breaks even in expectation at $m(\beta d)=(1-\beta)d$. Relative to rejecting the offer, the expected gain before the draw is
\begin{equation}\label{eq:residual-gain}
 g_\beta(d):=h_\beta(d)-d
 =\Prob(X\ge\beta d)\big[m(\beta d)-(1-\beta)d\big].
\end{equation}

\begin{theorem}[Mean excess above the acceptance threshold]\label{th:residual-life}
Let $X$ be unbounded and integrable, and fix $0<\beta<1$.
\begin{enumerate}
\item If $\limsup_{y\to\infty}m(y)/y<(1-\beta)/\beta$, there is a finite $K$ such that $R_M^\beta(X)\le rK$ on every ordered matroid of rank $r$. If $m(y)\le\bar m$ for all $y$, one can take $K=\bar m/(1-\beta)$. For interchangeable units, $R_{n,r}^\beta(X)/O_{n,r}(X)\to0$ as $n/r\to\infty$.
\item If $\liminf_{y\to\infty}m(y)/y>(1-\beta)/\beta$, then
\[
 \inf_M R_M^\beta(X)/O_M(X)>0
 \quad\Longleftrightarrow\quad
 g_\beta(d)>0\ \text{for every finite }d\ge0 .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Under the first hypothesis, \eqref{eq:residual-gain} gives $h_\beta(d)\le d$ above some $K$, including $K$. For bounded mean residual life this holds at every $d\ge\bar m/(1-\beta)$. Monotonicity of $h_\beta$ gives $h_\beta(d)\le K$ below $K$. The committed update on the constant offer $K$ is $\max\{K,d\}$, so Lemma~\ref{lem:comparison} gives $R_M^\beta(X)\le O_M(K)=rK$. On the other hand, fix any $a>0$. With $n/r\to\infty$, the number of offers of at least $a$ exceeds or equals $r$ with probability tending to one, by binomial concentration. Taking the first $r$ such offers gives $O_{n,r}(X)/r\ge a(1-o(1))$. Letting $a$ grow proves the limit.

If $g_\beta(d_0)\le0$ at a finite $d_0$, the monotone one-sale update maps $[0,d_0]$ into itself. Sophisticated welfare stays bounded while committed welfare with one unit grows without bound. This proves necessity in part~2.

For sufficiency, the strict tail inequality gives an $\eta>0$ such that $\E[X\mid X\ge\beta d]\ge(1+\eta)d$ for all large $d$. On this range,
\[
 g_\beta(d)\ge\frac{\eta}{1+\eta}\,\E[X\ind_{\{X\ge\beta d\}}].
\]
For $0<c\le\eta/(1+\eta)$ the right side covers $\E(cX-d)_+$ because $cX>d$ implies $X\ge\beta d$. On the remaining compact interval, $g_\beta$ has a positive minimum. Indeed, the representation of $h_\beta$ in Lemma~\ref{lem:comparison} and the strict inequality $X<\beta d$ make $h_\beta$ left-continuous. As a nondecreasing left-continuous function it is lower semicontinuous, and so is $g_\beta$. Reduce $c>0$ until $c\E X$ is below that minimum. We now have $\Phi_{cX}(d)=d+\E(cX-d)_+\le h_\beta(d)$ for every $d\ge0$. The lower comparison gives $R_M^\beta(X)\ge cO_M(X)$ on every matroid.
\end{proof}

For an absolutely continuous unbounded law with nondecreasing hazard rate, the conditional survival probability $\Prob(X>y+t\mid X>y)$ decreases weakly with $y$ for each $t\ge0$. Integrating in $t$ gives $m(y)\le m(0)=\E X$.

\subsection{Exponential offers}

\begin{proof}[Proof of Theorem~\ref{th:fixed-exponential}]
Write $H_m=\sum_{i=1}^m 1/i$, with $H_0=0$. The minimum of $i$ independent mean-one exponentials has mean $1/i$. After that minimum, the remaining excesses are again independent mean-one exponentials. Thus the $j$-th largest offer has mean $H_n-H_{j-1}$. Summing over $j\le r$ gives
\begin{equation}\label{eq:exp-prophet}
 P_{n,r}=r(1+H_n-H_r),\qquad P_{n,r}/r=L+O(1).
\end{equation}

\emph{Sophisticated welfare.}
Put $\epsilon=1-\beta$ and $w=1/\epsilon$, with $w=+\infty$ when $\beta=1$.
Let $A,B$ be the actual future rewards from declining and accepting, respectively, and put $d=A-B$. At a nonnegative cutoff $z$, an exponential offer exceeds the cutoff with probability $e^{-z}$ and has conditional mean $1+z$. The sophisticated seller's actual update is therefore
\begin{equation}\label{eq:exp-gain}
 B+h_\beta(d)=A+g(d),\qquad
 g(d)=
 \begin{cases}
 e^{-\beta d}(1-\epsilon d),& d\ge0,\\
 1-d,&d<0 .
 \end{cases}
\end{equation}
The unit cap in Theorem~\ref{th:residual-life} gives $R_{n,r}\le rw$ for $0<\beta<1$, since $m(y)=1$. At $\beta=0$ eager play earns $r$, and at $\beta=1$ online welfare is bounded by the prophet. Hence $R_{n,r}\le\min\{rw,P_{n,r}\}$ throughout.

For a lower bound take $1\le t\le w$ with $t$ finite and put $p=e^{-\beta t}/t$. For $d\ge0$,
\[
 g(d)\ge e^{-\beta d}(1-d/t)\ge e^{-\beta t}(1-d/t)=p(t-d).
\]
The first inequality uses $\epsilon\le1/t$. The second holds on both sides of $t$ because $e^{-\beta d}-e^{-\beta t}$ has the same weak sign as $t-d$. For $d<0$ the inequality $1-d\ge p(t-d)$ follows from $p\le1$ and $pt\le1$. Thus $B+h_\beta(d)\ge(1-p)A+p(t+B)$. Iterating this linear lower bound earns $t$ on each of the first $r$ independently marked offers, with mark probability $p$. Hence
\[
 R_{n,r}\ge t\,\E\min\{r,Z\},\qquad Z\sim\Bin(n,p).
\]
For large $L$ take $t=\min\{w,L-2\log L\}$. Then $np/r=e^{L-\beta t}/t\ge L$. Chebyshev's inequality gives $\Prob(Z<r)\le np/(np-r)^2\le L/[r(L-1)^2]$. Also $t\ge(1-2\log L/L)\min\{w,L\}$. These estimates and the upper bound give $R_{n,r}/r=(1+o(1))\min\{w,L\}$ uniformly in $\beta$. Dividing by \eqref{eq:exp-prophet} gives the first part of \eqref{eq:exp-ratios}. At $\beta=1$ it gives $O_{n,r}/P_{n,r}\to1$.

\emph{Naive welfare.}
With $j\ge1$ slots and $k$ offers remaining after the current one, the naive cutoff is $\beta d_{k,j}$, where $d_{k,j}=O_{k,j}-O_{k,j-1}\ge0$. Here $O_{k,0}=0$ and $O_{k,j}=k$ for $j\ge k$. To bound the difference, run the optimal $j$-slot policy virtually. Choose an index uniformly from $\{1,\ldots,j\}$ before any draw and skip the acceptance with that index if it occurs. The copied selections fit in $j-1$ slots and retain a fraction $1-1/j$ of the reward in expectation. Consequently
\[
 d_{k,j}\le O_{k,j}/j\le P_{n,j}/j .
\]
Conditional on acceptance at that state, the mean payment is $1+\beta d_{k,j}$. At most one acceptance occurs with $j$ slots left. Summing these bounds and using \eqref{eq:exp-prophet} and $\sum_{j=1}^r H_j=(r+1)H_r-r$ gives
\[
 \beta O_{n,r}\le N_{n,r}
 \le \sum_{j=1}^r\bigl(1+\beta P_{n,j}/j\bigr)
 =\beta P_{n,r}+(1+\beta)r-\beta H_r .
\]
The first inequality is the naive guarantee in \eqref{eq:bounds}. Since $O_{n,r}/P_{n,r}\to1$ and $r/P_{n,r}\to0$, the bounds give $N_{n,r}/P_{n,r}=\beta+o(1)$ uniformly in $\beta$.
\end{proof}

\subsection{Pareto offers}

For a Pareto law with exponent $p>1$, the conditional mean excess above $y\ge1$ is $m(y)=y/(p-1)$.

\begin{theorem}[Pareto offers]\label{th:pareto}
Suppose the offers are i.i.d.\ with $\Prob(X\ge x)=x^{-p}$ for $x\ge1$, where $p>1$. Write $\mu=p/(p-1)$ and let
\[
 c_p(\beta)=
 \begin{cases}
 0, & 0\le\beta\le 1-1/p,\\[2pt]
 [1-p(1-\beta)]^{1/p}/\beta, & 1-1/p<\beta\le1 .
 \end{cases}
\]
For every ordered matroid $M$ of rank $r$, writing $c=c_p(\beta)$,
\begin{equation}\label{eq:pareto}
 c\,O_M(X)\ \le\ R_M^\beta(X)\ \le\ c\,O_M(X)+(1-c)r\mu .
\end{equation}
If $\beta\le1-1/p$, the seller accepts every feasible offer and earns $r\mu$.
For interchangeable units, $R_{n,r}^\beta(X)/O_{n,r}(X)-c_p(\beta)\to0$ as $n/r\to\infty$, uniformly over $\beta\in[0,1]$.
\end{theorem}

\begin{proof}
If $\beta\mu\le1$, suppose all future selves accept every feasible offer. Their expected future rewards equal $\mu$ times the residual ranks. At a feasible element those ranks differ by at most one, so the cutoff is at most $\beta\mu\le1$. Every offer clears it. Backward induction gives $R_M^\beta(X)=r\mu$ and proves \eqref{eq:pareto} in this case.

Now suppose $\beta\mu>1$. Then $0<c\le1$, since $\beta^p\ge1-p(1-\beta)$ by convexity. Write $d$ for the continuation difference and $g(d)=h_\beta(d)-d$. Equivalently,
$g(d)=\E[(X-d)\ind_{\{X\ge\beta d\}}]$. For $d\le1/\beta$ every offer is accepted and $d+g(d)=\mu$. For $d\ge1/\beta$, the conditional mean above $\beta d$ is $\mu\beta d$, so
\[
 g(d)=(\mu\beta-1)\beta^{-p}d^{1-p}
     =\frac{c^p}{p-1}d^{1-p}
     =\E(cX-d)_+ .
\]
The last equality follows by integrating the Pareto tail above $d\ge c$.

At $d=1/\beta$ the two expressions agree, so $\Phi_{cX}(1/\beta)=\mu$. Since $\Phi_{cX}$ is nondecreasing, $h_\beta(d)=\max\{\mu,\Phi_{cX}(d)\}$ for all $d$. With $Y=cX+(1-c)\mu$, we have $\E Y=\mu$ and $Y\ge cX$. Thus
\[
 \Phi_{cX}(d)\le h_\beta(d)\le\Phi_Y(d).
\]
Lemma~\ref{lem:comparison} places $R_M^\beta(X)$ between $O_M(cX)=cO_M(X)$ and $O_M(Y)$. A policy for $Y$ can be run by transforming the observed $X$ and collects the shift at most $r$ times. This proves \eqref{eq:pareto}. For interchangeable units, $O_{n,r}(X)/r\to\infty$ by the threshold argument in Theorem~\ref{th:residual-life}. Dividing by $O_{n,r}(X)$ proves the asserted uniform convergence.
\end{proof}

Shifting the Pareto law shows why part~2 of Theorem~\ref{th:residual-life} requires positive gain at every finite continuation value. Add $b$ to every offer. If all later selves sell whenever they can, retaining a slot adds at most $\mu+b$ to the expected continuation reward. For $1-1/p<\beta<1$, take $b=(\beta\mu-1)/(1-\beta)$. Even the smallest offer, $1+b$, equals $\beta(\mu+b)$, so the current self sells too. Backward induction gives $R_M^\beta(X+b)=r(\mu+b)$. With interchangeable units and $n/r\to\infty$, the ratio to commitment tends to $c_p(\beta)>0$ for the original law and to zero for the shifted law. Both have the same limiting $m(y)/y$, since the shifted law has $m(y)=(y-b)/(p-1)$ for $y\ge1+b$. For the shifted law the gain in \eqref{eq:residual-gain} vanishes at the finite continuation $d=\mu+b$.

\section{Geometric discounting}\label{app:discount}

\subsection{The value of commitment}

As in Section~\ref{sec:commit}, let $w_i=\delta^{i-1}$ and $Y_i=w_iX_i$. Since the weights are nonincreasing, the eager policy selects a maximum-weight basis $B_{\rm gr}$. Write
\[
 b=\sum_{i\in B_{\rm gr}}w_i,\qquad W=\sum_{i\in S}w_i,\qquad W_j=\sum_{i=1}^j w_i .
\]
Each nonloop retains its original date, so a loop still counts as a period of waiting.

\begin{theorem}\label{th:discount-commit}
Let $M$ be an ordered matroid of positive rank. For $0\le\beta\le1$ and $0<\delta\le1$,
\begin{equation}\label{eq:discount-commit}
 \inf_{\text{equal-mean joint laws}}\frac{R^\delta}{O^\delta}
 =\frac{b}{\beta b+(1-\beta)W}
 \le A_M(\beta,\delta).
\end{equation}
For offers with common mean $\mu>0$, the bound $O^\delta-R^\delta\le(1-\beta)(W-b)\mu$ is sharp. For $r$ interchangeable units both bounds are sharp even for i.i.d.\ offers, so
\[
 A_{U_{r,n}}(\beta,\delta)=\frac{W_r}{\beta W_r+(1-\beta)W_n}.
\]
\end{theorem}
\begin{proof}
Normalize the common mean to one. Lemma~\ref{lem:bounds} gives $R^\delta\ge b$ and
\[
 O^\delta-R^\delta\le(1-\beta)(W-R^\delta)\le(1-\beta)(W-b).
\]
Dividing by $R^\delta$ gives the ratio bound. At $\beta=1$ the two sellers agree, so suppose $\beta<1$.

For sharpness, draw a random horizon $K\in\{1,\ldots,n\}$ with $\Prob(K\ge i)=w_i$. Conditional on $K=k$, draw $Y_1,\ldots,Y_k$ independently from \eqref{eq:two} with $\beta<a_k<1<H_k$ and set $Y_i=0$ for $i>k$.
Choose the supports $\{a_k,H_k\}$ pairwise disjoint, so the first offer reveals $K$ even if date~1 is a loop. The original offers have the required means since
\[
 \E X_i=\frac{\E Y_i}{w_i}=\frac{\Prob(K\ge i)}{w_i}=1.
\]

Given $K=k$, the seller faces the undiscounted problem on the first $k$ dates. Let $r_k$ and $m_k$ be the rank and number of nonloops among these dates.
By the proof of Theorem~\ref{th:commit}, the sophisticated seller earns $r_k$ in expectation and the committed seller's expected reward tends to $\beta r_k+(1-\beta)m_k$ as $H_k\to\infty$ and then $a_k\downarrow\beta$. We can keep the supports disjoint throughout.
The eager policy makes $r_k$ sales by date $k$, so
\[
 \E r_K=\sum_{i\in B_{\rm gr}}\Prob(K\ge i)=b,\qquad
 \E m_K=\sum_{i\in S}\Prob(K\ge i)=W.
\]
Thus $R^\delta=b$ and $O^\delta\to\beta b+(1-\beta)W$.

For the i.i.d.\ claim, draw the original offers $X_i$ independently from \eqref{eq:two} with $a>\beta\delta$. On any matroid, if all later selves are eager, their expected rewards equal the weights of their greedy residual bases.
By matroid exchange, accepting a feasible offer at date $i$ costs at most one element of a maximum-weight independent set of future dates. Its weight is at most $\delta w_i$. Since $w_i a>\beta\delta w_i$, backward induction gives $R^\delta=b$.

For $U_{r,n}$ we have $b=W_r$ and $W=W_n$. A committed seller can take the first $r-1$ offers and use his last unit for the first subsequent high offer, or for the final offer if none is high. At date $i\ge r$ he still has a unit with probability $(1-q)^{i-r}$. Since $qH\to1-a$ as $H\to\infty$, his expected reward tends to
\[
 W_{r-1}+(1-a)\sum_{i=r}^{n-1}w_i+w_n
 =W_n-a\sum_{i=r}^{n-1}w_i .
\]
As $a\downarrow\beta\delta$, this tends to $\beta W_r+(1-\beta)W_n$ since $\delta w_i=w_{i+1}$ for $i<n$.
\end{proof}

\paragraph{Two different waiting times.}
The inequality in \eqref{eq:discount-commit} can be strict. Allow one sale on $\{1,4\}$ and one on $\{2,3\}$. Take $\beta=\delta=1/2$. Here $b=3/2$ and $W=15/8$, so the guarantee over equal-mean joint laws is $8/9$.

For i.i.d.\ offers of mean one, the two blocks can be treated separately. In a block with dates $i<j$, put $d=\delta^{j-i}$. At date $i$ the sophisticated and committed sellers have cutoffs $\beta d$ and $d$, respectively. They disagree only when $\beta d\le X_i<d$, in which case waiting earns an additional $w_i(d-X_i)$ in expectation given $X_i$. Writing $X$ for a draw from the common distribution, we obtain
\[
 O^\delta-R^\delta
 =\E\left[\left(\tfrac18-X\right)\ind_{\{1/16\le X<1/8\}}
   +\tfrac12\left(\tfrac12-X\right)\ind_{\{1/4\le X<1/2\}}\right]
 \le\tfrac18 .
\]
The inequality follows because the intervals are disjoint. Since $R^\delta\ge3/2$, the ratio is at least $12/13$. With $a=1/4$ in \eqref{eq:two}, the sophisticated seller takes the first offer in each block, breaking the tie at date 2 in favor of acceptance. Thus $R^\delta=3/2$ and the loss tends to $1/8$ as $H\to\infty$, giving $A_M(1/2,1/2)=12/13$. If we use $a=1/16$ in the first block and $a=1/4$ in the second, the loss tends to $3/16$. The ratio then tends to $8/9$ even though the offers are independent.

\subsection{The prophet comparison}

For $A\subseteq E$, write $\rk_w(A)=\max\{\sum_{i\in I}w_i:I\subseteq A,\,I\in\mathcal I\}$.

\begin{theorem}\label{th:weighted}
For i.i.d.\ offers on an ordered matroid $M$, put $p=1-\beta+\beta b/W$. Then
\begin{equation}\label{eq:weighted}
 \frac{\E\rk_w(B_p)}{Wp}\le C_M(\beta,\delta)
 \le\frac{b}{\beta\delta b+(1-\beta\delta)W}.
\end{equation}
\end{theorem}
\begin{proof}
In the proof of Theorem~\ref{th:rank} replace $X$ by $w_iX$ in the definition of $Q$ at date $i$, keeping $A,B$ in date-one units.
Every independent set has weight at most $b$ and is contained in $S$. Thus $P=P_M^\delta$ satisfies $P\le bt+WL_X(t)$ for $t\ge0$, and in particular $P\le W\mu$.
For $d=A-B\ge0$, the first inequality at $t=\beta d/w_i$ gives
\[
 Q_i=B+\beta d+w_iL_X(\beta d/w_i)
 \ge w_i P/W+(1-p)A+pB .
\]
For $d<0$, $Q_i=B+w_i\mu$ and the same bound follows from $P\le W\mu$.
The linear recursion pays $w_iP/W$ whenever $i$ is feasible.
Because arrival weights are nonincreasing, greedy selection among the marks attains $\rk_w(B_p)$.
Its expectation is $p$ times the expected sum of the weights encountered at feasible steps.
This proves the lower bound.

The upper bound is immediate if $\beta\delta=1$. Otherwise use \eqref{eq:two} with $\beta\delta<a<1$. The proof of Theorem~\ref{th:discount-commit} gives $R^\delta=b$.
If all offers in $S$ are low, the prophet earns $ab$. If $i$ is the only nonloop with a high offer, the prophet can take it. These events and the upper bound at $t=a$ give
\[
 ab(1-q)^m+Hq(1-q)^{m-1}W\le P^\delta\le ab+(1-a)W .
\]
Since $Hq\to1-a$ as $H\to\infty$, both bounds tend to $ab+(1-a)W$. Letting $a\downarrow\beta\delta$ gives the upper bound in \eqref{eq:weighted}.
\end{proof}

For $U_{r,n}$ with fixed $r$ and $\delta<1$, the commitment guarantee in Theorem~\ref{th:discount-commit} tends to $(1-\delta^r)/(1-\beta\delta^r)$ as $n\to\infty$.
If $r$ grows, the eager comparison gives $R^\delta/P^\delta\ge W_r/W_n\ge1-\delta^r$, even with dependent equal-mean offers.
Taking $n\to\infty$ in the upper bound of \eqref{eq:weighted} also gives
\[
 \frac{(1-\beta\delta)\delta^r}{1-\beta\delta^{r+1}}
 \le\sup_{n\ge r}\big[1-C_{U_{r,n}}(\beta,\delta)\big]\le\delta^r .
\]

\subsection{One sale}

For one sale over an infinite horizon of i.i.d.\ offers, the committed seller's guarantee against the prophet is $1/(1+\delta)$ under geometric discounting, $0<\delta<1$ (Boshuizen \cite{Bos94}).
Kim and Perchet \cite{KP26} attain it by a quantile rule and use the sum of the weights to choose a quantile under other discount profiles.

For $U_{1,n}$ we have $W=W_n$ and $b=1$. Write $\alpha_n^\delta=\inf_F O_n^\delta/P_n^\delta$, $C_n(\beta,\delta)=C_{U_{1,n}}(\beta,\delta)$, and put
\[
 Q_n=\beta\delta+(1-\beta\delta)W,\qquad
 a_n=\beta\delta(1-1/W),\qquad m_n^\delta=\min\{\alpha_n^\delta,Q_n^{-1}\}.
\]
For one slot, the commitment guarantee in Theorem~\ref{th:discount-commit} has denominator $\beta+(1-\beta)W$. The denominator $Q_n$ comes from comparison with the prophet.

\begin{corollary}\label{cor:discount}
For every $n\ge2$,
\begin{equation}\label{eq:fixed-discount}
 \frac{1-a_n^n}{Q_n}\le C_n(\beta,\delta)\le\frac1{Q_n}.
\end{equation}
For fixed $\delta<1$, $C_n(\beta,\delta)\to(1-\delta)/(1-\beta\delta^2)$, with relative gap in \eqref{eq:fixed-discount} at most $\delta^{2n}$ uniformly in $\beta$.
\end{corollary}
\begin{proof}
The weighted rank is the weight of the earliest marked offer, or zero if none is marked.
Its expectation is $p\sum_{j=0}^{n-1}[\delta(1-p)]^j=p(1-a_n^n)/(1-a_n)$.
Apply \eqref{eq:weighted} and $W(1-a_n)=Q_n$.
For $\delta<1$, $W\le(1-\delta)^{-1}$ gives $a_n\le\beta\delta^2$, and $W\to(1-\delta)^{-1}$ gives the limit.
At $\beta=1$ this is the rational constant of \cite[Corollary~4.5(ii)]{Bos94}.
\end{proof}

\begin{theorem}\label{th:joint}
For $n\ge16$, uniformly in $\beta\in[0,1]$ and $0<\delta\le1$,
\begin{equation}\label{eq:joint}
 \left(1-\sqrt{\frac{\log n}{n-1}}\right)m_n^\delta
 \ \le\ C_n(\beta,\delta)\ \le\ m_n^\delta .
\end{equation}
Whenever $W\ge4$, the lower bound $(1-W^{-1/2})m_n^\delta$ also holds.
\end{theorem}
\begin{proof}
Use the notation $G,L,\ell,\epsilon$ of Appendix~\ref{app:finite}. In current-date units the recursions are now
\[
 v_{k+1}=G(\delta v_k)-\ell(\delta v_k),\qquad o_{k+1}=G(\delta o_k),
 \qquad v_1=o_1=\mu .
\]
As before, $v_k$ is nondecreasing, since the update is $\mu+\E[(\delta v-X)\ind_{\{X<\beta\delta v\}}]$.
With $R=v_n$, the Lipschitz property bounds $o_n-R$ by $\sum_{k<n}\delta^{n-1-k}\ell(\delta v_k)\le\sum_{k<n}\ell(\delta v_k)$.

If $v_{k+1}-v_k\le\eta R/W$ for some $k<n$, then
\[
 L(\delta v_k)\le\eta R/W+(1-\delta+\epsilon\delta)v_k .
\]
For every $y\ge0$, the pathwise bound $\max_i w_i X_i\le y+\sum_i w_i\pos{X_i-y}$ gives $P_n^\delta\le y+WL(y)$.
At $y=\delta v_k$ this yields $P_n^\delta\le(Q_n+\epsilon\delta+\eta)R$.
Otherwise the values $\delta v_k$ are separated by more than $\delta\eta R/W$.
An offer $x$ in $[\beta\delta v_k,\delta v_k)$ has $x<\delta v_k\le x+\epsilon\delta R$.
It can belong to at most $1+\epsilon W/\eta$ such intervals.
Integrating the loss over $x$ proves, for every $\eta>0$,
\begin{equation}\label{eq:discount-dichotomy}
 C_n(\beta,\delta)\ge
 \min\left\{\frac1{Q_n+\epsilon\delta+\eta},
 \frac{\alpha_n^\delta}{1+\epsilon\delta+\epsilon^2\delta W/\eta}\right\}.
\end{equation}
For $\epsilon>0$ take $\eta=\epsilon\sqrt{\delta W}$ and write $e=\epsilon(\delta+\sqrt{\delta W})$.
The two denominators become $Q_n+e$ and $1+e$.
At $\epsilon=0$, $C_n=\alpha_n^\delta$.

If $W\ge4$, put $\kappa=(\sqrt W-1)^{-1}$ and $z=Q_n-1$.
Then $e\le\epsilon(1+\sqrt W)\le\kappa z$, using $\epsilon\le1-\beta\delta$.
The two lower bounds are at least $1/[1+(1+\kappa)z]$ and $\alpha_n^\delta/(1+\kappa z)$.
Write $z_0=(\alpha_n^\delta)^{-1}-1\le1$ by independence of the weighted offers \cite{KS78,SC84}. The first bound is at least $1/[(1+\kappa)Q_n]$. For $z\le z_0$ the second is at least $\alpha_n^\delta/(1+\kappa)$. For $z\ge z_0$ its ratio to $1/Q_n$ is $\alpha_n^\delta(1+z)/(1+\kappa z)$, nondecreasing since $\kappa\le1$, and at least $1/(1+\kappa)$ at $z_0$. Thus $C_n(\beta,\delta)\ge m_n^\delta/(1+\kappa)=(1-W^{-1/2})m_n^\delta$.

For uniformity in $\delta$, if $\delta\le1-(\log n)/n$, Corollary~\ref{cor:discount} bounds the relative gap to $m_n^\delta$ by $\delta^{2n}\le n^{-2}$.
Otherwise monotonicity of $W_n(\delta)$ in $\delta$ yields
\[
 W_n(\delta)\ge\frac{1-[1-(\log n)/n]^n}{(\log n)/n}
 \ge\frac{n-1}{\log n}\ge4.
\]
The bound for $W\ge4$ now proves \eqref{eq:joint}. The upper bounds use $R\le O$ and \eqref{eq:weighted}.
\end{proof}

For example, if $n(1-\delta_n)\to\lambda$ and $n(1-\beta_n)\to\theta$, both finite, then $Q_n\to1+(\theta+\lambda)(1-e^{-\lambda})/\lambda$, with the last fraction interpreted as one at zero.
Along any subsequence on which $\alpha_n^{\delta_n}$ converges, Theorem~\ref{th:joint} gives the smaller of that limit and the reciprocal of this expression.

\section{Offers with equal marginal means}\label{app:dependent}

\subsection{Independent offers and one sale}

Take $\delta=1$. In Section~\ref{sec:independent} the last two offers are rarely positive. Varying the number of such offers gives a bound for every $\beta$.

\begin{theorem}\label{th:independent}
For $n\ge2$ let $\epsilon=1-\beta$ and $D=1+(n-1)\epsilon$. With one sale and independent offers of equal positive mean,
\begin{equation}\label{eq:independent}
 \frac{1+\epsilon}{2D+\epsilon}\le C_n^{\rm ind}(\beta)
 \le\frac{1+\epsilon}{2D}.
\end{equation}
The ratio of the upper bound to the lower bound is at most $1+1/(2n)$. The lower bound is exact when $\beta(n-1)$ is a positive integer.
\end{theorem}
\begin{proof}
Normalize all means to one. Write $V_i$ for the sophisticated value from date $i$ onward, with $V_{n+1}=0$ and $V_1=R$. For $\beta=0$ the seller takes the first offer and $P\le n$. Taking all offers independently equal to $H$ with probability $1/H$ and zero otherwise gives $P\to n$, proving \eqref{eq:independent} in this case.

\emph{Lower bound.}
For $\beta>0$ cap each offer at its acceptance threshold. Put
\[
 Y_i=\min\{X_i,\beta V_{i+1}\},\qquad a_i=\E Y_i,\qquad
 S_i=\sum_{j=1}^i a_j,\qquad S_0=0 .
\]
Independence makes the thresholds deterministic. The decision at $i$ gives
\begin{align*}
 \beta(V_i-V_{i+1})
 &=\E\pos{X_i-\beta V_{i+1}}
   -\epsilon\E[X_i\ind_{\{X_i\ge\beta V_{i+1}\}}]\\
 &\ge\beta-a_i .
\end{align*}
Summing over all dates gives $S_n\ge\beta(n-R)$. Summing over the first $i$ dates gives
\[
 \beta V_{i+1}\le\beta R+S_i-\beta i
 \le\beta R+\epsilon S_i=:T_i,
\]
since $a_j\le1$. As $T_i$ is nondecreasing, the first $i$ capped offers all lie in $[0,T_i]$.

Write $Z_i=\E\max_{j\le i}Y_j$ and $Z_0=0$. For $y,z\in[0,T_i]$ we have $\max\{z,y\}\le y+(1-y/T_i)z$. Applying this with $y=Y_i$ and $z$ the preceding maximum gives, by independence and induction,
\[
 Z_i\le a_i+(1-a_i/T_i)Z_{i-1}
 \le\frac{T_i+\epsilon}{1+\epsilon}.
\]
Indeed, substituting the preceding bound with $T_{i-1}=T_i-\epsilon a_i$ leaves slack $\epsilon a_i(1-a_i)/[(1+\epsilon)T_i]$. Adding back the entire expected excess gives
\[
 P\le n-S_n+Z_n
 \le \frac{n(1+\epsilon)-S_n+\beta R+\epsilon}{1+\epsilon}
 \le \frac{2n\epsilon+2\beta R+\epsilon}{1+\epsilon}.
\]
Use $R\ge1$ to obtain the lower bound.

\emph{Upper bound.}
At $\beta=1$, take the first $n-1$ offers equal to one and the last equal to $H$ with probability $1/H$ and zero otherwise. Then $R=O=1$ and $P\to2$. For $0<\beta<1$ put
\[
 m=\lfloor\beta(n-1)\rfloor,\qquad f=\beta(n-1)-m,\qquad k=n-m-1 .
\]
The last $k\ge1$ offers each pay $H$ with probability $1/H$ and zero otherwise. If $m=0$, a deterministic first offer of one clears the cutoff $\beta V_2\le\beta(n-1)<1$, and $P\to n$. This suffices since $2D\le n(1+\epsilon)$.

For $m\ge1$, let offer $i\le m$ pay $t_i=1+(i-1)\epsilon$ with probability $1/t_i$ and zero otherwise. At date $m+1$ use
\[
 \Prob(X_{m+1}=\beta k)=\frac{f}{\beta k},\qquad
 \Prob(X_{m+1}=H)=\frac{1-f}{H},
\]
putting the remaining mass at zero. Since $\beta k=f+m\epsilon>f$, these probabilities are valid for large $H$. All draws are independent and have mean one.

Since $V_{m+2}\le k$, the seller accepts either positive value at $m+1$. Thus
\[
 V_{m+1}=1+\left(1-\frac{f}{\beta k}-\frac{1-f}{H}\right)V_{m+2}
 \le 1+k-f/\beta=1+m\epsilon/\beta .
\]
Inductively $\beta V_{i+1}\le t_i$ and $V_i=1+(1-1/t_i)V_{i+1}\le1+(i-1)\epsilon/\beta$ for $i\le m$. In particular $R=1$. Since the $t_i$ increase, the expected maximum $B_i$ of the first $i$ offers satisfies $B_0=0$ and $B_i=1+(1-1/t_i)B_{i-1}$ for $1\le i\le m$. It follows that $B_m=(1+m\epsilon)/(1+\epsilon)$. As $H\to\infty$ the contribution from realizations with an offer of $H$ tends to $k+1-f=D$. On the other realizations the prophet can take the largest of the first $m$ offers. Hence
\[
 \liminf_{H\to\infty}P\ge D+B_m
 =\frac{2D+\epsilon(1-f)}{1+\epsilon}.
\]
This proves the upper bound and gives equality in the lower bound for $f=0$. The ratio of the two bounds in \eqref{eq:independent} is $1+\epsilon/(2D)\le1+1/(2n)$.
\end{proof}

\subsection{Arbitrary dependence}

\begin{proposition}[Dependent offers]\label{prop:dependent}
Let $M$ be an ordered matroid of rank $r\ge1$ with $m$ nonloops. Over all joint laws of nonnegative offers with a common positive mean,
\[
 \inf\frac{R_M^{\beta,\delta}}{P_M^\delta}=\frac bW
 =\frac{\sum_{i\in B_{\rm gr}}w_i}{\sum_{i\in S}w_i}.
\]
At $\delta=1$ the guarantee is $r/m$ for every $\beta$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:bounds}, $R^\delta\ge\mu b$ and $P^\delta\le\mu W$.
For sharpness, take $H>1$ and $X_1=1$.
Independently at each step multiply $X_{i-1}$ by $H$ with probability $1/H$ and by zero otherwise.
This nonnegative martingale has mean one at every date.

List the eager basis indices as $b_1<\cdots<b_r$.
The $j$th acceptance time $\tau_j$ of any online policy satisfies $\tau_j\ge b_j$, since eager acceptance achieves the rank of every prefix.
Set $\tau_j=n$ when there is no $j$th acceptance.
The $j$th collected reward, zero in that event, is at most $w_{b_j}X_{\tau_j}$.
Bounded-time optional sampling gives $\E X_{\tau_j}=1$, so $O^\delta\le b$ and $R^\delta=O^\delta=b$.

For each $i\in S$, the probability that $i$ is the last date with a positive offer is at least $H^{1-i}(1-1/H)$. On this event the prophet can take $X_i=H^{i-1}$ at date $i$. Summing over these disjoint events gives $(1-1/H)W\le P^\delta\le W$. Hence $R^\delta/P^\delta\to b/W$ as $H\to\infty$.
\end{proof}

\section{Bounded offers with a prescribed mean}\label{app:bounded}

Dividing the offers in \eqref{eq:two} by their high value $H$ puts their support in $[0,1]$ and preserves the welfare ratios. Their mean $1/H$ tends to zero as $H\to\infty$. Here the offers are i.i.d.\ on $[0,1]$ with a prescribed mean $0<\mu\le1$.
For $r$ interchangeable units write $A_{n,r}^{(\mu)}$ for the resulting guarantee against commitment and $C_{n,r}^{(\mu)}$ for that against the prophet.
Take $\delta=1$ unless specified. The eager policy gives $R\ge r\mu$, and $O\le P\le r$, so both ratios are at least $\mu$.
For comparison with the unrestricted commitment bound, put $D=\beta r+(1-\beta)n$, $U=r/D$, and $\sigma=\tfrac12\sqrt{(1-r/n)/r}$.

\begin{theorem}\label{th:mean-cap}
Put $m=\max\{\mu,U\}$. Then
\[
 (1-\sigma)m\le C_{n,r}^{(\mu)}(\beta)\le A_{n,r}^{(\mu)}(\beta)
 \le\min\left\{1,\frac m{1-\sigma(1-\beta m)}\right\},
 \qquad A_{n,r}^{(\mu)}(\beta)\ge m .
\]
As $r\to\infty$, both guarantees are $m(1+O(r^{-1/2}))$ uniformly in $n\ge r$, $\beta$, and $\mu$.
At fixed $r,\beta<1$, and $\mu>0$, both tend to $\mu$ as $n\to\infty$.
\end{theorem}
\begin{proof}
Eager acceptance gives $R\ge r\mu$, and $P\le r$.
Thus $\mu$ bounds both ratios below.
Theorem~\ref{th:commit} gives the additional online lower bound $U$, and Corollary~\ref{cor:capacity} gives the prophet lower bound $(1-\sigma)U$.

Set $f(q)=\E\min\{r,\Bin(n,q)\}$.
We claim that $f(q)\ge(1-\sigma)\min\{r,nq\}$.
At $q_0=r/n$, this follows from the binomial estimate in Corollary~\ref{cor:capacity}.
Above $q_0$ use monotonicity.
Below $q_0$ use $f(0)=0$ and concavity, since $f'(q)=n\Prob(\Bin(n-1,q)\le r-1)$ is nonincreasing.

For the upper bound take values $a=\beta\mu$ and $1$, with probability $q=\mu(1-\beta)/(1-\beta\mu)$ of one.
The case $\beta=\mu=1$ is immediate.
The mean is $\mu$.
Backward induction gives eager acceptance, so $R=r\mu$.
By Lemma~\ref{lem:twoval}, $O=P=r\beta\mu+(1-\beta\mu)f(q)$.
Replacing $f(q)$ by $\min\{r,nq\}$ gives $P_0=\min\{r,\mu D\}$, so $r\mu/P_0=m$.
The binomial estimate now gives $P\ge P_0[1-\sigma(1-\beta m)]$.
For $\mu<1$ and $\beta<1$, the same upper bound can be approached with strict choices by raising $a$ slightly and adjusting $q$ to preserve the mean.
In the fixed-$r$ limit, $q>0$ gives $P=O\to r$ for this law.
At $\mu=1$ all offers equal one.
\end{proof}

\begin{proposition}\label{prop:mean-zero}
Let $M$ be an ordered matroid of positive rank. At $\beta=0$ and $0<\delta\le1$, the four prescribed-mean ratios satisfy
\[
 \inf_F\frac{R^{0,\delta}}{P^\delta}=\inf_F\frac{R^{0,\delta}}{O^\delta}
 =\inf_F\frac{N^{0,\delta}}{P^\delta}=\inf_F\frac{N^{0,\delta}}{O^\delta}
 =\frac{\mu b}{\E\rk_w(B_\mu)} .
\]
\end{proposition}
\begin{proof}
Both sellers are eager and earn $\mu b$.
The prophet's maximum is convex in each offer with the others fixed.
The chord bound $h(x)\le(1-x)h(0)+xh(1)$ on $[0,1]$ and independence let us replace each offer by a Bernoulli variable of mean $\mu$, increasing the expected maximum weakly.
For Bernoulli offers, accept each feasible offer of value $1$ and decline every zero. Since the arrival weights are nonincreasing, this rule makes weighted greedy selections from the positive offers.
This attains $\rk_w(B_\mu)$ online on every realization, hence maximizes both denominators in expectation.
\end{proof}

At $\beta=0$, different rules for ties at zero can select different offers, but all give the same worst-case ratios.
To prove the lower bound for every tie rule, induct on the number of offers left. The claim is that expected reward covers $\mu$ times the maximum available basis weight.
Skip a loop. For a feasible element $i$ of weight $w_i$ write $b_c$ for the maximum basis weight still available after acceptance.
Passing on this offer leaves at least $b_c$. The current weight is largest among those still to arrive, so some maximum-weight basis contains $i$ and weighs $w_i+b_c$.
The seller accepts every positive offer and earns $\mu w_i$ in expectation at the current date even if he turns down a zero.
With either decision the remaining rewards cover $\mu b_c$ by induction.
For the reverse bound at $\mu<1$, use offer values $e$ and $1$, with $0<e<\mu$ and mass $(\mu-e)/(1-e)$ at one.
Every feasible offer is now strictly worth taking at $\beta=0$. As $e\downarrow0$, the online policy that takes feasible ones approaches the Bernoulli denominator.

For the Bernoulli law, the error comes from a shortage of ones. Take $n=2r$, $\mu=1/2$ and $\beta=0$ in Theorem~\ref{th:mean-cap}. If $Z$ is the number of ones, the prophet receives $\min\{Z,r\}$. The count is centered at $r$, but only its deviations below $r$ reduce the reward.
For $Z\sim\Bin(2r,1/2)$ their expected size is
\[
 \E\pos{r-Z}=\frac r2\binom{2r}{r}4^{-r}.
\]
To evaluate the sum, use $(r-j)\binom{2r}{j}=r[\binom{2r-1}{j}-\binom{2r-1}{j-1}]$ for $j<r$. The terms cancel except at $j=r-1$.
Substitute this value in Proposition~\ref{prop:mean-zero} and divide by $m=1/2$. For both benchmarks Stirling's formula gives
\[
 \left(1-\tfrac12\binom{2r}{r}4^{-r}\right)^{-1}
 =1+\frac1{2\sqrt{\pi r}}+O(r^{-1}).
\]

\subsection{The single-sale transition}

In the one-slot problem fix $0<\mu<1$. Use $C_n^{(\mu)}$ for $C_{n,1}^{(\mu)}$ and $\alpha_n^{(\mu)}=\inf_F O_n/P_n$ for the classical guarantee when $F$ must have mean $\mu$ and support in $[0,1]$.
For $0<v<1$, replace each excess $x=(X-v)_+$ by $1-v$ with probability $x/(1-v)$ and by zero otherwise, independently across draws. This preserves the conditional mean $x$ and weakly increases the expected maximum by convexity in each coordinate. After replacement, the maximum is $1-v$ if any of the $n$ excesses is positive and zero otherwise. For $\E(X-v)_+\le\kappa v/n$, define
\[
 g_n(v,\kappa)=
 \frac{v}{v+(1-v)\left[1-\left(1-\min\{\kappa v/[n(1-v)],1\}\right)^n\right]} .
\]

\begin{theorem}\label{th:mean-window}
Put $\epsilon=1-\beta$. For every $\eta>0$,
\begin{align}
 C_n^{(\mu)}(\beta)&\ge
 \min\left\{g_n(\mu,n\epsilon+\eta/\mu),
 \frac{\alpha_n^{(\mu)}}{1+\epsilon+n\epsilon^2/\eta}\right\},\label{eq:mean-low}\\
 C_n^{(\mu)}(\beta)&\le
 \min\left\{\alpha_n^{(\mu)},
 \frac{\mu}{1-(1-\beta\mu)[(1-\mu)/(1-\beta\mu)]^n}\right\}.\label{eq:mean-up}
\end{align}
If $n(1-\beta_n)\to\theta\in[0,\infty)$, then
\[
 C_n^{(\mu)}(\beta_n)-
 \min\left\{\alpha_n^{(\mu)},\frac{\mu}{1-(1-\mu)e^{-\theta\mu/(1-\mu)}}\right\}\to0 .
\]
\end{theorem}
\begin{proof}
With $R=v_n$ use the two cases in the proof of \eqref{eq:discount-dichotomy} at $\delta=1$, so $W=n$. If all increments exceed $\eta R/n$, the bound on $o_n-R$ there gives the second term of \eqref{eq:mean-low} since $o_n\ge\alpha_n^{(\mu)}P_n$.
Otherwise some $v=v_k$ satisfies $L(v)\le\epsilon v+\eta R/n$.
Since $\mu\le v\le R\le1$, $nL(v)\le(n\epsilon+\eta/\mu)v=:\kappa v$.
If $v=1$ the ratio is one.
For $v<1$ each excess $\pos{X-v}$ lies in $[0,1-v]$.
The expected maximum of independent excesses increases weakly on replacing each by a variable on $\{0,1-v\}$ of the same mean, by separate convexity.
Hence
\[
 P_n\le v+(1-v)\left[1-\left(1-\frac{L(v)}{1-v}\right)^n\right],
 \qquad R/P_n\ge g_n(v,\kappa).
\]
For fixed $\kappa$, $g_n(v,\kappa)$ is nondecreasing in $v$.
Indeed, writing $s=(1-v)/v$ gives $g_n=1/(1+h(s))$ where $h(s)=s[1-(1-\min\{\kappa/(ns),1\})^n]$.
For $s\le\kappa/n$ we have $h(s)=s$. On the rest of the domain, put $a=\kappa/(ns)$.
The derivative is $1-(1-a)^{n-1}[1+(n-1)a]$, which is nonnegative
since the product decreases from one as $a$ increases on $[0,1]$.
This gives $g_n(v,\kappa)\ge g_n(\mu,\kappa)$ throughout the required range.

For the upper bound, use the law on $\{\beta\mu,1\}$ from Theorem~\ref{th:mean-cap}. It gives $R=\mu$.
A high offer is absent with probability $[(1-\mu)/(1-\beta\mu)]^n$, so \eqref{eq:mean-up} follows using $R\le O$.
To compare the bounds as $n$ grows, take $\eta=n^{-1/2}$ in \eqref{eq:mean-low}.
When $n\epsilon\to\theta$ the second denominator tends to one, while $n\epsilon+\eta/\mu\to\theta$.
Thus the first lower bound and the behavioral upper bound have the same limit, the displayed function of $\mu$ and $\theta$.
Together with the classical upper bound this gives the stated convergence.
\end{proof}

The behavioral part of the bound tends to $1/(1+\theta)$ as the mean is sent to zero.
If the mean stays fixed, the limiting value of the same term as $\theta\to\infty$ is $\mu$.

\subsection{Fully naive sellers}

\begin{proposition}
At $\delta=1$ and fixed $\beta,\mu$, both prescribed-mean naive ratios on $U_{r,n}$ tend to $\max\{\beta,\mu\}$ if $r\to\infty$ and $n/r\to\infty$.
\end{proposition}
\begin{proof}
For independent equal-mean offers a naive seller earns at least $r\mu$ on any matroid.
Induct on the number of offers remaining, writing $s$ for the rank of the residual matroid.
A coloop adds its mean and a loop can be skipped.
At any other element the acceptance threshold $t$ is fixed before the current offer is seen, and the two future ranks are $s-1$ and $s$.
The inductive lower bound is therefore
\[
 (s-1)\mu+\E[X\ind_{\{X\ge t\}}]+\mu\Prob(X<t)
 =s\mu+\E[(X-\mu)\ind_{\{X\ge t\}}]\ge s\mu .
\]
The last inequality holds because conditioning on an upper tail can only increase the mean.
Now $P\le r$ gives the lower bound $\mu$, and $N\ge\beta O$ together with Corollary~\ref{cor:capacity} at $\beta=1$ gives the limiting lower bound $\beta$.

If $\mu>\beta$, let the offer equal $1$ with probability $(\mu-\beta)/(1-\beta)$ and $\beta$ otherwise.
All feasible offers are taken by the naive seller, while the expected number of high offers is much larger than $r$.
Hence $N=r\mu$ and $O/r,P/r\to1$.
For $0<\mu\le\beta<1$, assign values $1,\beta,0$ probabilities $q=\sqrt{r/n}$, $p=(\mu-q)/\beta$, and $1-p-q$, respectively.
These probabilities are valid eventually and give mean $\mu$.
An additional slot is worth at most one to a committed seller, so the naive seller takes every feasible positive offer.
Conditional on such an offer its mean is $\mu/(p+q)$.
Thus $N\le r\mu/(p+q)=r(\beta+o(1))$.
The policy that accepts only offers of value $1$ when feasible earns $\E\min\{r,\Bin(n,q)\}=r(1-o(1))$. This bounds both denominators from below.
At $\beta=1$ use rationality and Corollary~\ref{cor:capacity}.
\end{proof}

\section{Thinning and the classical fixed-capacity limit}\label{app:rational}

\begin{lemma}[Thinning]\label{lem:thin}
Fix $N\ge n\ge r$ and an offer law $F$. Independently at each of
$N$ dates, draw from $F$ with probability $n/N$ and otherwise offer
zero. For the resulting law $G$ and $\xi_n=1/(2\sqrt n)$,
\[
 O_{N,r}(G)\le(1+\xi_n)O_{n,r}(F),\qquad
 P_{N,r}(G)\ge(1-\xi_n)P_{n,r}(F).
\]
\end{lemma}
\begin{proof}
Let $J\sim\Bin(N,n/N)$ count the draws from $F$. Revealing their
dates in advance gives $O_{N,r}(G)\le\E O_{J,r}(F)$, while
$P_{N,r}(G)=\E P_{J,r}(F)$. For $j>n$ the insertion argument in
Lemma~\ref{lem:critical} gives $O_{j,r}(F)\le(j/n)O_{n,r}(F)$.
For $j<n$, keeping $j$ uniformly chosen draws retains in expectation
a fraction $j/n$ of the prophet's reward, so
$P_{j,r}(F)\ge(j/n)P_{n,r}(F)$. Both values are nondecreasing in
the horizon. Average over $J$ and use
$\E(J-n)_+=\E(n-J)_+=\tfrac12\E|J-n|\le\sqrt n/2$.
\end{proof}

Taking the infimum of the ratio bound over $F$ gives
$\alpha_{N,r}\le[(1+\xi_n)/(1-\xi_n)]\alpha_{n,r}$ for all $N\ge n$.
Taking the limit superior in $N$ and then the limit inferior in $n$
proves that $\alpha_{*,r}=\lim_n\alpha_{n,r}$ exists.


\begin{thebibliography}{99}

\small
\setlength{\itemsep}{3pt}
\setlength{\parsep}{0pt}

\bibitem{Anon26}
Anonymous. \href{https://doi.org/10.5281/zenodo.23404235}{Asymptotic i.i.d.\ prophet inequalities: Fixed-capacity limits and certified two-unit bounds}. Unrefereed manuscript, version 0.1.0-candidate, October 15, 2026.

\bibitem{Bos94}
F.~A. Boshuizen. \href{https://doi.org/10.1006/jmva.1994.1037}{Optimal stopping-related inequalities for iid random variables when the future is discounted}. \emph{Journal of Multivariate Analysis} 50, 115--131, 1994.

\bibitem{BPV26}
J. Brustle, S. Perez-Salazar, and V. Verdugo. \href{https://doi.org/10.1287/moor.2024.0413}{Splitting guarantees for prophet inequalities via nonlinear systems}. \emph{Mathematics of Operations Research} 51, 877--904, 2026.

\bibitem{CGW23}
L. Cai, J. Gardner, and S.~M. Weinberg. \href{https://arxiv.org/abs/2309.14555}{Optimal stopping with multi-dimensional comparative loss aversion}. In \emph{WINE}, 95--112, 2023.

\bibitem{CFHOV21}
J. Correa, P. Foncea, R. Hoeksma, T. Oosterwijk, and T. Vredeveld. \href{https://doi.org/10.1287/moor.2020.1105}{Posted price mechanisms and optimal threshold strategies for random arrivals}. \emph{Mathematics of Operations Research} 46, 1452--1478, 2021.

\bibitem{CGZ26}
J. Correa, E. Gergatsouli, and B. Ziliotto. \href{https://doi.org/10.1016/j.orl.2026.107542}{The role of commitment in optimal stopping}. \emph{Operations Research Letters} 70, 107542, published online 2026.

\bibitem{CO24}
A. Cristi and S. Oren. \href{https://arxiv.org/abs/2406.13911}{Planning against a prophet: A graph-theoretic framework for making sequential decisions}. In \emph{ACM Conference on Economics and Computation}, 2024.

\bibitem{DFKL20}
P. D\"utting, M. Feldman, T. Kesselheim, and B. Lucier. \href{https://doi.org/10.1137/20M1323850}{Prophet inequalities made easy: Stochastic optimization by pricing nonstochastic inputs}. \emph{SIAM Journal on Computing} 49, 540--582, 2020.

\bibitem{Fang26}
Y. Fang. \href{https://hexagonmath.org/2612.00548v1}{The infinite horizon is worst for the two-choice i.i.d.\ prophet inequality}. Hexagon:2612.00548v1, 2026.

\bibitem{FFG22}
F.~V. Fomin, P. Fraigniaud, and P.~A. Golovach. \href{https://doi.org/10.1016/j.mathsocsci.2022.06.001}{Present-biased optimization}. \emph{Mathematical Social Sciences} 119, 56--67, 2022.

\bibitem{GW07}
S.~R. Grenadier and N. Wang. \href{https://doi.org/10.1016/j.jfineco.2006.01.002}{Investment under uncertainty and time-inconsistent preferences}. \emph{Journal of Financial Economics} 84, 2--39, 2007.

\bibitem{HS21}
P. Heidhues and P. Strack. \href{https://doi.org/10.1257/aer.20191258}{Identifying present bias from the timing of choices}. \emph{American Economic Review} 111, 2594--2622, 2021.

\bibitem{HK82}
T.~P. Hill and R.~P. Kertz. \href{https://doi.org/10.1214/aop/1176993861}{Comparisons of stop rule and supremum expectations of i.i.d.\ random variables}. \emph{Annals of Probability} 10, 336--345, 1982.

\bibitem{HKLV25}
E. Husi\'c, Z.~K. Koh, G. Loho, and L.~A. V\'egh. \href{https://doi.org/10.1007/s10107-024-02116-w}{On the correlation gap of matroids}. \emph{Mathematical Programming} 210, 407--456, 2025.

\bibitem{JMZ26}
J. Jiang, W. Ma, and J. Zhang. \href{https://doi.org/10.1287/moor.2023.0221}{Tightness without counterexamples: A new approach and new results for prophet inequalities}. \emph{Mathematics of Operations Research} 51, 956--987, 2026.

\bibitem{Kertz86}
R.~P. Kertz. \href{https://doi.org/10.1016/0047-259X(86)90095-3}{Stop rule and supremum expectations of i.i.d.\ random variables: A complete comparison by conjugate duality}. \emph{Journal of Multivariate Analysis} 19, 88--112, 1986.

\bibitem{KP26}
J. Kim and V. Perchet. \href{https://arxiv.org/abs/2606.30118v2}{Effective horizons for prophet inequalities with discounted i.i.d.\ rewards}. arXiv:2606.30118, 2026.

\bibitem{KKO22}
J. Kleinberg, R. Kleinberg, and S. Oren. \href{https://doi.org/10.1016/j.geb.2022.03.007}{Optimal stopping with behaviorally biased agents: The role of loss aversion and changing reference points}. \emph{Games and Economic Behavior} 133, 282--299, 2022.

\bibitem{KOR16}
J. Kleinberg, S. Oren, and M. Raghavan. \href{https://arxiv.org/abs/1603.08177}{Planning problems for sophisticated agents with present bias}. In \emph{ACM Conference on Economics and Computation}, 343--360, 2016.

\bibitem{KW12}
R. Kleinberg and S.~M. Weinberg. \href{https://arxiv.org/abs/1201.4764}{Matroid prophet inequalities}. In \emph{ACM Symposium on Theory of Computing}, 123--136, 2012.

\bibitem{KM26}
J. Kong and K. Murthy. \href{https://arxiv.org/abs/2602.18756v2}{Multiunit i.i.d.\ prophet inequalities via extreme value asymptotics}. arXiv:2602.18756, 2026.

\bibitem{KS78}
U. Krengel and L. Sucheston. On semiamarts, amarts, and processes with finite value. In J. Kuelbs, ed., \emph{Probability on Banach Spaces}, Advances in Probability and Related Topics 4, 197--266, 1978.

\bibitem{LNY21}
Q. Li, J. Nasiry, and P. Yu. \href{https://isom.hkust.edu.hk/sites/isom/files/2023-07/OptimalStopping20Aug2021.pdf}{Optimal stopping under present-biased preferences}. Working paper, 2021.

\bibitem{MGLP25}
M. Molina, N. Gast, P. Loiseau, and V. Perchet. \href{https://doi.org/10.1137/1.9781611978322.38}{Prophet inequalities: Competing with the top $\ell$ items is easy}. In \emph{ACM--SIAM Symposium on Discrete Algorithms}, 1270--1307, 2025.

\bibitem{OR99}
T. O'Donoghue and M. Rabin. \href{https://doi.org/10.1257/aer.89.1.103}{Doing it now or later}. \emph{American Economic Review} 89, 103--124, 1999.
\bibitem{OR01}
T. O'Donoghue and M. Rabin. \href{https://doi.org/10.1162/003355301556365}{Choice and procrastination}. \emph{Quarterly Journal of Economics} 116, 121--160, 2001.

\bibitem{SC84}
E. Samuel-Cahn. \href{https://doi.org/10.1214/aop/1176993150}{Comparison of threshold stop rules and maximum for independent nonnegative random variables}. \emph{Annals of Probability} 12, 1213--1216, 1984.

\bibitem{Yan11}
Q. Yan. \href{https://doi.org/10.1137/1.9781611973082.56}{Mechanism design via correlation gap}. In \emph{ACM--SIAM Symposium on Discrete Algorithms}, 710--719, 2011.
\end{thebibliography}
\end{document}